\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=29mm,right=29mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Universal norm attainment and Hilbertian Calkin algebras},
  pdflang={en},
  pdfauthor={Daniel Kmita and Carlos Lizama},
  pdfsubject={Banach spaces and operator theory},
  pdfkeywords={Calkin algebras, norm attainment, reflexive operator spaces, renorming}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\field}{\mathbb{D}_{\theta}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathcal A}
\newcommand{\K}{\mathcal K}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\LL}{\mathcal L}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\PP}{\mathcal P}
\newcommand{\Cal}{\operatorname{Cal}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\absc}{\overline{\operatorname{aconv}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\wk}{\rightharpoonup}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\T}{\mathbb T}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\begin{document}
\begin{center}
{\LARGE\bfseries Universal norm attainment and\\Hilbertian Calkin algebras\par}
\vspace{8pt}
{\large Daniel Kmita\textsuperscript{a} and Carlos Lizama\textsuperscript{b}\par}
\vspace{6pt}
{\small
\textsuperscript{a}Departamento de Matem\'atica, Universidade Federal de Santa Catarina,\\
Campus Universit\'ario Trindade, 88040-900 Florian\'opolis, SC, Brazil\\
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}\\[4pt]
\textsuperscript{b}Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile,\\
Las Sophoras 165, Estaci\'on Central, Santiago, Chile\\
Corresponding author\quad\href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}\par}
\end{center}

\begin{abstract}
We construct separable real and complex Banach spaces on which every bounded linear operator attains its norm and whose Calkin algebras are isomorphic to $\ell_2$ as Banach spaces.
On each space and on every finite power, a dense $G_\delta$ set of equivalent norms gives universal norm attainment.
We realize and classify the unitizations of weighted coordinatewise products on $\ell_2$ with weights in $[0,1]$.
The associated matrix algebras yield continuum many pairwise nonisomorphic noncommutative Calkin algebras over each field.
The proof uses a renorming criterion formulated in terms of weak limits of elementary tensors.
For finite-dimensional Calkin algebras the tensor condition is automatic whenever the full operator space is reflexive and the underlying space is separable.
\end{abstract}
\par

\section{Introduction}
A bounded linear operator $T$ on a Banach space $X$ attains its norm if $\norm{Tx}=\norm T$ for some unit vector $x$.
We say that $X$ has \emph{universal norm attainment} if every bounded linear operator on $X$ attains its norm.
Khatskevich, Ostrovskii and Shulman \cite[Problem~8]{KOS} asked whether an infinite-dimensional Banach space can have this property.
In the examples of Lin, Lei and Sheng \cite{LLS} and Xiang \cite{Xiang}, every operator is a scalar multiple of the identity plus a compact operator.

Write $\LL(X)$ for the bounded linear operators on $X$ and $\K(X)$ for the compact operators.
In these examples the Calkin algebra $\Cal(X)=\LL(X)/\K(X)$ is one-dimensional.
Must it be finite-dimensional whenever $X$ has universal norm attainment?
We prove that over either scalar field the Calkin algebra can be isomorphic to $\ell_2$ as a Banach space.
We also show that it can be noncommutative, even when a dense $G_\delta$ set of equivalent norms on $X$ gives universal norm attainment.

Motakis and Pelczar-Barwacz \cite[Theorem~1.2]{MP} constructed Hilbertian Calkin algebras, and Liu and Shen \cite[Corollary~10.10]{LiuShen} obtained isometric realizations of the weighted unitizations in \eqref{product} below.
The spaces used in these realizations admit finite-dimensional decompositions \cite[Theorem~1.2]{MP}, \cite[Lemma~7.9]{LiuShen}.
This rules out universal norm attainment under any equivalent norm.
Indeed, as Ostrovskii observed \cite[Problem~12.1]{Ost}, universal norm attainment forces $\LL(X)$ to be reflexive.
The finite-rank partial sum projections are uniformly bounded and converge strongly to the identity.
Reflexivity would give a subsequence converging weakly to the identity in $\LL(X)$.
Since $\K(X)$ is weakly closed, the identity would be compact.

\subsection{Main result}
Let $\F$ be $\R$ or $\C$, put $H=\ell_2(\F)$ and let $(\mathbf e_j)_{j\ge1}$ be its unit vector basis.
Given a sequence $\theta=(\theta_j)_{j\ge1}$ with $0\le\theta_j\le1$, use the notation $\theta ab=(\theta_j a_j b_j)_{j\ge1}$ for $a,b\in H$.
Define $\A_\theta=\F\oplus_1 H$ by
\begin{equation}\label{product}
 (\lambda,a)(\mu,b)=(\lambda\mu,\lambda b+\mu a+\theta ab).
\end{equation}
This is the unitization of $H$ with the weighted coordinatewise product.
Associativity follows coordinatewise, and $\norm{\theta ab}_2\le\norm a_2\norm b_2$ gives submultiplicativity of $\norm{(\lambda,a)}_{\A}=|\lambda|+\norm a_2$.
The unit is $\one=(1,0)$.
On the equivalent norms of a fixed space we use the distance
\[
 d(D,N)=\sup_{x\ne0}\left|\log\frac{D(x)}{N(x)}\right|.
\]

\begin{theorem}\label{main}
For either scalar field $\F$ and every $\theta\in[0,1]^{\N}$ there exist a separable infinite-dimensional reflexive Banach space $X$ over $\F$ and a bounded linear map $a\mapsto R_a$ from $H$ to $\LL(X)$ with the following properties.
\begin{enumerate}
\item Every $T\in\LL(X)$ has a unique representation
\[
 T=\lambda I+R_a+K,\qquad (\lambda,a)\in\A_\theta,\quad K\in\K(X).
\]
We have $R_aR_b=R_{\theta ab}$.
The map $(\lambda,a)\mapsto\lambda I+R_a+\K(X)$ is an isomorphism of Banach algebras from $\A_\theta$ onto $\Cal(X)$.
\item The spaces $\K(X)$ and $\LL(X)$ are separable and reflexive.
\item There is a dense $G_\delta$ set of equivalent norms $N$ on $X$ for which both $N$ and its dual norm $N^*$ are strictly convex and every bounded linear operator on $(X,N)$ attains its norm.
\end{enumerate}
\end{theorem}

Write $B_u=\lambda I+R_a$ for $u=(\lambda,a)$. Under the identification in part~(1), $B$ is a bounded unital multiplicative section of the quotient map. It is the same section for every equivalent norm.

\begin{corollary}\label{continuum}
Over each scalar field there are continuum many pairwise nonisomorphic separable Banach spaces with universal norm attainment whose Calkin algebras are Hilbertian and pairwise nonisomorphic as Banach algebras.
One may take all the weights strictly positive and tending to zero.
\end{corollary}

\begin{corollary}\label{summands}
For each integer $m\ge1$ and either scalar field there is a space $X$ with universal norm attainment and Hilbertian Calkin algebra such that $X$ is a topological direct sum of $m$ pairwise nonisomorphic infinite-dimensional closed subspaces.
Every finite topological direct sum decomposition of $X$ has at most $m$ infinite-dimensional summands.
\end{corollary}

Exactly $m-1$ positive weights suffice in Corollary~\ref{summands}. We obtain a different type of decomposition by taking several copies of the same space.

\begin{corollary}\label{finitepowers}
Let $X$ be a space constructed in Theorem~\ref{main}. For each integer $n\ge2$, the space $X^n$ admits a dense $G_\delta$ set of equivalent norms with universal norm attainment and strict convexity of the norm and its dual. There is an isomorphism of Banach algebras
\[
              \Cal(X^n)\simeq M_n(\A_\theta).
\]
For each fixed $n$ and either field this gives continuum many pairwise nonisomorphic noncommutative Hilbertian Calkin algebras.
\end{corollary}

\subsection{A renorming criterion}
To explain the role of tensor products, recall the argument for Ostrovskii's observation.
If every operator on $X$ attains its norm, then rank-one operators and James's theorem \cite{James} give reflexivity of $X$.
Thus $(X\widehat\otimes_\pi X^*)^*=\LL(X)$.
Given $T\in\LL(X)$, take a unit vector $x$ norming $T$ and a norm-one functional $f$ with $f(Tx)=\norm T$.
Then $T$ attains its norm on $x\otimes f$.
Another application of James's theorem gives reflexivity of the tensor product and hence of $\LL(X)$.
Dantas, Jung and Mart\'inez-Cervantes \cite{DJM} obtained further obstructions using James boundaries.

We give sufficient conditions for a space with reflexive $\LL(X)$ to admit a dense $G_\delta$ set of norms with universal norm attainment.
For a nonzero Banach space $X$ put
\[
 [x,f](T)=f(Tx),\qquad
 \mathcal E_X=\{[x,f]:x\in X,\ f\in X^*\}\subset\LL(X)^* .
\]
Write $\operatorname{Seq}_w(\mathcal E_X)$ for the set of weak limits of sequences in $\mathcal E_X$.
We call a Banach space Hilbertian if it is isomorphic to a Hilbert space.

\begin{theorem}[Renorming criterion]\label{criterion}
Let $X$ be a nonzero separable real or complex Banach space with $\LL(X)$ reflexive.
Suppose that $X$ and $X^*$ admit equivalent norms $p$ and $p_\star$, respectively, such that for some $\kappa>0$ and for $P=p,p_\star$,
\begin{equation}\label{fourth}
 y_i\wk y\quad\Longrightarrow\quad
 \liminf_i P(y_i)^4\ge P(y)^4+\kappa\liminf_i P(y_i-y)^4 .
\end{equation}
Assume that $\Cal(X)$ is Hilbertian, that the quotient map admits a bounded linear section, and that
\begin{equation}\tag{T}\label{tensorcondition}
                 \K(X)^\perp\subseteq\operatorname{Seq}_w(\mathcal E_X).
\end{equation}
Then there is a dense $G_\delta$ set of equivalent norms $N$ on $X$ for which $N$ and $N^*$ are strictly convex and every bounded operator on $(X,N)$ attains its norm.
\end{theorem}

The auxiliary norms in \eqref{fourth} can be chosen independently. The proof uses neither commutativity of the quotient nor multiplicativity of the section.
Condition~\eqref{tensorcondition} asks for a single sequence of elementary tensors for each functional annihilating the compact operators. In Lemma~\ref{uniform} we show that one can then choose both factors weakly null with uniform bounds.
For the spaces of Theorem~\ref{main}, we prove the more precise identity
\[
 \operatorname{Seq}_w(\mathcal E_X)=\mathcal E_X+\K(X)^\perp
\]
and show that $\K(X)^\perp$ is a complemented copy of $\ell_2$ in $X\widehat\otimes_\pi X^*$ (Corollary~\ref{tensorlimits}).

\begin{corollary}\label{finitedim}
Let $X$ be a nonzero separable real or complex Banach space with $\LL(X)$ reflexive and $\Cal(X)$ finite dimensional. If $X$ and $X^*$ admit equivalent norms satisfying \eqref{fourth}, then the conclusion of Theorem~\ref{criterion} holds.
\end{corollary}

We extend the generic norm-attainment conclusion of Xiang \cite[Proposition~A]{Xiang} from real scalar-plus-compact spaces to spaces over either field with finite-dimensional Calkin algebra.
In the scalar case the section is $\lambda\mapsto\lambda I$, and Xiang's auxiliary norms $p,p^*$ satisfy \eqref{fourth}.
We show that \eqref{tensorcondition} is automatic in the finite-dimensional case by proving that weak limits of elementary tensors with both factors weakly null form a norm-dense linear subspace of $\K(X)^\perp$ whenever $X$ is separable and $\LL(X)$ is reflexive.
We also prove that the hypotheses of Theorem~\ref{criterion} pass to finite powers and their nonzero complemented subspaces (Proposition~\ref{stability}). In Corollary~\ref{finitepowers} the norm is chosen on the whole product.

\subsection{Earlier results and the main difficulty}
Lin, Lei and Sheng \cite{LLS} obtained examples over both scalar fields.
Xiang's construction uses a subspace of a reflexive space with a finite-dimensional decomposition, following the solution by Wang and Zhu \cite{WZ} of the reflexive scalar-plus-compact problem.
We use the numbering of the first version of \cite{Xiang} throughout.
Its second version records the earlier work of Lin, Lei and Sheng.

Argyros and Haydon \cite{AH} realized the scalar field as a Calkin algebra by constructing a space with the scalar-plus-compact property.
Motakis \cite{Mot} realized $C(K)$ isometrically for every compact metric space $K$.
The examples of Motakis and Pelczar-Barwacz \cite{MP} include $\A_\theta$ for constant weight one.
For constant weight zero, Laustsen and Skillicorn \cite{LaSk} obtained this algebra with a bounded multiplicative section using the quotient by the weakly compact operators on Read's space.
The result of Liu and Shen \cite[Corollary~10.10]{LiuShen} applies to every $\A_\theta$ because the coordinate lines of $H$ are two-sided ideals forming a boundedly complete $1$-unconditional decomposition.
Their Theorem~1.1 also gives an isometric unital multiplicative section.

In \cite[Theorem~1.1, $J=0$]{KL} we realized every finite-dimensional unital Banach algebra with norm-one identity as the Calkin algebra of a space $X$ with reflexive $\LL(X)$.
Here we construct spaces with an infinite-dimensional quotient for which $\LL(X)$ remains reflexive and universal norm attainment holds for a dense $G_\delta$ set of norms.

The passage from a scalar quotient to an infinite-dimensional one changes the renorming argument.
Suppose that $T=B_u+K$ with $K$ compact.
For bounded sequences $z_i\wk x$ in $X$ and $g_i\wk f$ in $X^*$ we have
\[
 g_i(Tz_i)=g_i(Kz_i)+q_i(u),\qquad q_i(v)=g_i(B_vz_i)\quad(v\in\A_\theta).
\]
The compact term converges to $f(Kx)$.
For a scalar quotient the remaining information is a single scalar.
Here $q_i$ may converge weakly to $q$ while $\liminf_i\norm{q_i}>\norm q$.

This already occurs on the finite-dimensional blocks in our construction.
At each sufficiently large level $n$ one block contains a copy of the algebra truncated to its first $n$ ideal coordinates.
Let $e_n$ be its unit and let $g_n$ read the $n$th ideal coordinate in that block.
The action is multiplication by the truncation of $u=(\lambda,a)$, so
\[
                  q_n(\lambda,a)=g_n(B_{(\lambda,a)}e_n)=a_n .
\]
The $q_n$ have norm one in $\A_\theta^*$ and converge weakly to zero, since $a_n\to0$ for every $a\in\ell_2$ and $\A_\theta$ is reflexive.

We account for this loss of norm by including the squared Hilbert norm of the entire quotient functional in \eqref{weights}.
If $q_i\wk q$ and $|\cdot|$ is the dual norm arising from $\F\oplus_2 H$, then
\[
             |q_i|^2-|q|^2=|q_i-q|^2+o(1).
\]

We generalize Xiang's scalar correction argument \cite[\S2.4]{Xiang} by using \eqref{tensorcondition} to realize a prescribed functional on the quotient as a weak limit of elementary tensors in $\LL(X)^*$.
In taking the two suprema that define the operator norm, one can choose the vector and the functional from different corrected pairs.
Assuming that an operator fails to attain its norm, we prove that near equality forces the two choices to come from the same pair.
Once the indices agree, we improve the error bound in the comparison of weights from $O(t+\eps)$ in \eqref{comparison} to $O(\eps)$ in \eqref{finecomp}, where $\eps=o(t)$.
The Hilbert space identity then controls the loss of norm in the quotient coordinate.

\subsection{Outline of the proof}
We must determine all operators modulo compacts and realize the functionals in \eqref{tensorcondition}.
In Sections~\ref{blocks}--\ref{operators} we build an ambient space on which the prescribed actions are bounded.
We separate these actions from the rule selecting successive groups of functionals in the recursive norm.
An average of almost orthogonal vectors in $H^*$ then makes a functional small on a whole orbit.
One additional block cancels every prescribed action on the preceding blocks.
This determines the coefficient $(\lambda,a)$ of an arbitrary operator modulo compacts.
In Section~\ref{traces} we pass to a subspace $X$ on which a sequence of traces recovers the individual coordinates and yields reflexivity of $\LL(X)$.

In Section~\ref{geometry} we prove a uniform version of \eqref{tensorcondition} and verify it for our examples.
In Sections~\ref{samples} and~\ref{finish} we prove Theorem~\ref{criterion} and complete the proof of Theorem~\ref{main}.
In Section~\ref{consequences} we classify the algebras $\A_\theta$, analyze their idempotents and prove Corollaries~\ref{continuum}--\ref{finitepowers}.

Finally, we can control the norms of the section and of the quotient identification at the same time.
For each $\delta>0$ one can choose a norm $N$ in Theorem~\ref{main}(3) such that, for all $u=(\lambda,a)\in\A_\theta$,
\begin{equation}\label{introalmost}
 (1+\delta)^{-1}\norm u_{\A}\le\inf_{K\in\K(X)}\norm{B_u+K}_N
 \le\norm{B_u}_N\le(1+\delta)\norm u_{\A},
\end{equation}
where $\norm u_{\A}=|\lambda|+\norm a_2$ and $\norm{\cdot}_N$ is the operator norm induced by $N$.
In Section~\ref{norms} we prove \eqref{introalmost} and explain why equality throughout is impossible for a strictly convex norm with universal norm attainment.

\section{A recursive norm with prescribed actions}\label{blocks}
Fix $\theta\in[0,1]^\N$.
We construct the real space first and pass to the complex field in Section~\ref{traces}.
The scalar selection used below comes from \cite[\S\S2--3]{WZ} and \cite[\S3.1]{Xiang}.
We give the precise form needed here to separate that input from the change in the recursive norm.
As usual, $I<J$ means $\max I<\min J$ for two nonempty finite sets of indices.
The same notation for vectors refers to their supports.

\subsection{Scalar coefficients}
Let $\Gamma$ be a set ordered as $\N$.
For $B\subset\Gamma$ let $Q_B$ denote the corresponding coordinate restriction.
Products and square roots of nonnegative arrays on $\Gamma$ are taken coordinatewise.
We will use the following consequence of \cite[(23)--(24)]{Xiang}.

\begin{lemma}\label{coeff}
There are positive integers $q_h$, $h\ge1$, with $3q_h^{-1/4}<2^{-h-1}$, and families $C_h$ of nonnegative finitely supported unit vectors in $\ell_2(\Gamma)$ satisfying
\begin{equation}\label{orth}
 2\norm c_\infty\le 2^{-h},\qquad
 \ip c{c'}\le 2^{-\min(h,h')}\quad(c\in C_h,\ c'\in C_{h'},\ h\ne h').
\end{equation}
Fix $h$ and $0<e<1/8$.
One can successively select finite averages of successive, finitely supported probability vectors as follows.
At each step, given any lower bound on the length of the average, one can first choose an integer $L$.
From any list of $L$ successive probability vectors supported after all previous lists one can then select a consecutive segment of at least the prescribed length.
Let $\nu_l$ be the arithmetic mean on the segment selected at step $l$.
The choices can be made so that for every set $J$ of $q_h$ steps there exists $c\in C_h$ with
\begin{equation}\label{coeffavg}
 \left\|\sqrt{q_h^{-1}\sum_{l\in J}\nu_l}-c\right\|_2\le\sqrt{2}\,e.
\end{equation}
\end{lemma}
\begin{proof}
Use $q_h=P_h$ and $C_h$ of \cite[\S3.1]{Xiang}.
There $P_h^{-1/4}\le2^{-h-6}$ and $\norm c_\infty\le2/\sqrt{P_h}$, so the bound on $q_h$ and the first part of \eqref{orth} follow.
The second part is (23) there.
In the notation of that section let $\delta=2^{-h}$ and $\varphi(m)=\log_2(1+m)$.
Choose $n_l$ larger than the prescribed lower bound and the initial length threshold there for $(P_h,\delta)$.
Require also $\delta\sqrt{\varphi(n_l)}$ to exceed the cardinalities of the supports of all averages previously chosen.
Apply the selection preceding (24) in \cite{Xiang} with parameters $(n_l,\delta,e^2)$.
It gives $L$ before the list is specified.
It then gives a segment of length at least $n_l$, a normalized $(n_l,\delta)$-average $u_l$ in the auxiliary space of \cite{Xiang} and a nonnegative dual unit ball element $v_l$ supported on $\supp u_l$ with
\[
 \norm{u_l v_l-\nu_l}_1<e^2,\qquad v_l(u_l)>1-e^2>3/4 .
\]
The support conditions hold for any $q_h$ selected terms, even if intermediate terms are omitted.
Thus, for $\beta=q_h^{-1}\sum_{l\in J}u_l v_l$, the vector $c=\sqrt{\beta/\norm\beta_1}$ belongs to $C_h$.
The distance in $\ell_1$ between $\beta/\norm\beta_1$ and the mean of the $\nu_l$ is at most $2e^2$.
Use $(\sqrt u-\sqrt v)^2\le|u-v|$.
\end{proof}

\subsection{The blocks and the code}
Write $p_n$ for truncation to the first $n$ coordinates of $H$.
Let $\A_{\theta,n}$ be the algebra in \eqref{product} with $\ell_2^n$ in place of $H$ and weights $\theta_1,\ldots,\theta_n$.
We identify $\ell_2^n$ with the sequences supported in the first $n$ coordinates by extension by zero.
The map $(\lambda,a)\mapsto(\lambda,p_n a)$ is a contractive unital algebra homomorphism.
Put $m_n=2^{4n}$.
Starting at a sufficiently large integer $n_0$, to be fixed in Section~\ref{traces}, use two successive blocks at each level $n$,
\[
          F_n=\A_{\theta,n},\qquad D_n=\ell_\infty^{m_n}(\A_{\theta,n}).
\]
Number the blocks consecutively, writing $(E_i)_{i\ge1}$ for the resulting sequence.
Block indices and levels are distinct.
We call $F_n$ the free block of level $n$ and denote its unit by $e_n$.
On the algebraic sum of the blocks let $P_I$ restrict to a block interval $I$.
For $a\in H$ let $R_a$ act in every algebra entry at level $n$ by left multiplication by $(0,p_n a)$.
Thus
\begin{equation}\label{action}
 R_a R_b=R_{\theta ab},\qquad
 \norm{R_a|_{E_i}}\le\norm a_2,\qquad
 (\lambda I+R_a)e_n=(\lambda,p_n a)\in F_n .
\end{equation}
For the countable choices in the construction use the subfield
\[
       \field=\mathbb Q(\theta_1,\theta_2,\ldots)\subset\R .
\]
It is countable, since each element uses only finitely many weights, and dense in $\R$.
Let $\M$ consist of the identity and the $R_a$ for $a\in c_{00}(\N,\field)$ with $\norm a_2\le1$.
If $R_a,R_b\in\M$, then $\theta ab$ has entries in $\field$ and $\norm{\theta ab}_2\le1$.
Thus $\M$ is a countable multiplicative monoid.
Its elements have matrices over $\field$ on each block and commute with the block restrictions.

Put $\D=\{2^{8k}: k\ge6\}$, $a_d=d^{-1/8}$ for $d\in\D$.
Form $\Gamma$ by interleaving the ordinary coordinates $c_i$ and the coordinates $\gamma_d$, each in increasing order.
Let $\omega$ be the array with entries $a_d$ at $\gamma_d$ and zero elsewhere.
Then $\norm\omega_1=1/32$ and $\norm\omega_2^2=1/3072$.
For each label $h\in\N$ put
\[
 A_h=\{\alpha\in c_{00}(\Gamma,\field):\norm\alpha_2\le1,\quad
             |\alpha|\le2c\ \text{for some }c\in C_h\}.
\]
A group $G$ consists of $h$, a vector $\alpha_G\in A_h$, and finitely supported block functionals $b_\gamma$ with coordinates in $\field$ for $\gamma\in\supp\alpha_G$ such that $g_G=\sum_\gamma\alpha_G(\gamma)b_\gamma\ne0$.
We use the natural coordinate bases on the blocks.
Order groups by the actual block supports of $g_G$.
The component supports within a group may overlap.

Following the coding of \cite{GM,WZ,Xiang}, choose pairwise disjoint infinite sets $H_d\subset[d,\infty)\cap\N$ leaving an infinite complement.
Assign distinct labels in the complement to all finite nonempty strings $(d,G_1,\ldots,G_j)$, exceeding $d$, all labels in the string and all block indices in the supports of its group functionals.
This is possible by enumeration. A $d$-chain consists of $d$ successive groups.
Its first label belongs to $H_d$ and each later label is the code of $d$ and the preceding groups. A label on a chain determines its length, its position and the entire preceding string.
In particular it does not need to determine the group at its own position.

\subsection{The additional action on a chain}
Start with $\mathcal F_d^{(0)}=\{0\}$.
At stage $k$ the available components at $c_i$ are the points of the dual unit ball of $E_i$ with coordinates in $\field$, supported on $i$.
At $\gamma_d$ use all finite sums $\sum_r s_r f_r$ with $s_r\in\field$, $\sum_r|s_r|\le1$ and $f_r\in\mathcal F_d^{(k)}$. A group is available at stage $k$ when all its components are available there.
To form $\mathcal F_d^{(k+1)}$ keep the previous functionals and adjoin all functionals
\begin{equation}\label{test}
       a_d\sum_l t_l\sum_{j=1}^d b_{lj}\, g_{G_{lj}} P_{I_l} M_l ,
       \qquad \norm t_{4/3}\le1,\quad \norm{(b_{lj})_{j=1}^d}_4\le1 .
\end{equation}
Here $(I_l)_l$ is a finite list of successive finite intervals, all $t_l,b_{lj}$ belong to $\field$, and each $(G_{lj})_{j=1}^d$ is a $d$-chain of groups available at stage $k$.
For each interval choose $M_l\in\M$ independently.
Since $a_d$ is a negative power of two, all the new functionals still have coordinates in $\field$.
The code uses the groups before composition with $M_l$.
This is the change to the norm in \cite[(25)]{Xiang}.
It allows further composition on the right while preserving every prefix of the chain.

Write $\mathcal F_d=\bigcup_k\mathcal F_d^{(k)}$. For a finite block vector $z$ put $\rho_d(z)=\sup_{f\in\mathcal F_d}|f(z)|$ and
\[
 \Psi(z)_{c_i}=\norm{z(i)}_{E_i},\qquad
 \Psi(z)_{\gamma_d}=\rho_d(z),\qquad \norm z=\norm{\Psi(z)}_2 .
\]
By finite-dimensional duality and density of the allowed coefficients,
\begin{equation}\label{rho}
 \rho_d(z)=a_d\sup\left(\sum_l
       \left(\sum_{j=1}^d |g_{G_{lj}}(P_{I_l}M_lz)|^{4/3}\right)^3\right)^{1/4}.
\end{equation}
Any finite collection of available groups is available at a common stage.
The families at each stage are stable under interval restrictions and right composition by $M\in\M$, by intersecting the outer intervals and replacing $M_l$ by $M_lM$.
Consequently $\Psi(P_I Mz)\le\Psi(z)$ coordinatewise.
For every available group,
\begin{equation}\label{gbound}
 |g_G(P_I Mz)|\le\ip{|\alpha_G|}{\Psi(P_I z)}\le\norm{P_I z}.
\end{equation}
These bounds also hold stage by stage with the corresponding profiles.

For a single block, at most one interval and one group in that interval contribute in \eqref{rho}.
The best upper bounds $C_k$ for the stage norms on original unit blocks satisfy $C_0=1$ and $C_{k+1}^2\le1+\norm\omega_2^2 C_k^2$.
It follows that
\begin{equation}\label{single}
 \norm z_{E_i}\le\norm z\le C_*\norm z_{E_i}\quad(z\in E_i),\qquad
 C_*=(3072/3071)^{1/2}.
\end{equation}
The triangle inequality now gives finiteness on the algebraic sum.
Let $E$ be its completion.
The finitely supported unit ball over $\field$ is dense in the unit ball of $H$.
Approximating first on finite block vectors gives $\norm{R_a}\le\norm a_2$ for all $a\in H$.
Each profile coordinate is a seminorm, whence
\[
       \norm{\Psi(z)-\Psi(w)}_2\le\norm{z-w}.
\]
Thus $\Psi$ extends continuously to $E$, with $\norm z=\norm{\Psi(z)}_2$ and $\Psi(R_a z)\le\Psi(z)$ for $\norm a_2\le1$.
The block decomposition has contractive interval projections.

\begin{lemma}\label{est}
For successive finite block vectors $z_i$,
\begin{equation}\label{estimates}
 \left(\sum_i\norm{z_i}^4\right)^{1/4}\le\left\|\sum_i z_i\right\|
      \le C\left(\sum_i\norm{z_i}^{4/3}\right)^{3/4},
 \qquad C=(1-2^{3/4}\norm\omega_2)^{-1}.
\end{equation}
For $B\subset\Gamma$ and successive intervals $J_i$,
\begin{equation}\label{partial}
       \sum_i\norm{Q_B\Psi(P_{J_i}z)}_2^4\le\norm{Q_B\Psi(z)}_2^4 .
\end{equation}
In particular $E$ is reflexive.
\end{lemma}
\begin{proof}
For each $d$, concatenate tests chosen on the $J_i$ after restricting the outer intervals to $J_i$.
Their actions remain admissible.
This bounds the $\ell_4$ norm of the numbers $\rho_d(P_{J_i}z)$ by $\rho_d(z)$.
The ordinary coordinates have the same bound.
Minkowski's inequality gives \eqref{partial} and the lower estimate.

For the upper estimate let $C_m$ be the best constant for at most $m$ terms.
In a test consider the interval hull of each group support intersected with its outer interval.
Omit empty intersections.
For hulls meeting only one $z_i$, collect the contributions according to $i$.
Keeping the original chains and actions on each $z_i$ and dropping unused nonnegative terms in \eqref{rho} gives a bound $(\sum_i\rho_d(z_i)^{4/3})^{3/4}$ by Minkowski's inequality.
The remaining contributing hulls meet at least two terms and are successive.
Each $z_i$ meets at most two such hulls, since each must cross an endpoint of its supporting interval.
By \eqref{gbound} the evaluation on one hull is bounded by $C_m$ times the $\ell_{4/3}$ norm of the norms of the terms it meets.
Bounding the outer $\ell_4$ norm by the $\ell_{4/3}$ norm gives a total cost at most $2^{3/4}a_d C_m(\sum_i\norm{z_i}^{4/3})^{3/4}$.
For the terms meeting a single support, use the mixed norm inequality
\[
 \left(\sum_\gamma\left(\sum_i\Psi(z_i)_\gamma^{4/3}\right)^{3/2}\right)^{1/2}
 \le \left(\sum_i\norm{z_i}^{4/3}\right)^{3/4},
\]
which follows from Minkowski's inequality with exponent $3/2$.
Taking $\ell_2$ over all coordinates now gives $C_m\le1+2^{3/4}\norm\omega_2 C_m$.

The lower estimate implies bounded completeness, since a bounded sequence of initial sums that is not Cauchy would yield successive interval sums with norms bounded below.
The upper estimate implies shrinking, since a functional uniformly positive on successive unit blocks would give linear growth of their partial sums.
These two properties give reflexivity.
\end{proof}

\section{Selection of groups uniformly over the actions}\label{select}
We develop the block estimates of \cite[\S4]{Xiang} for \eqref{test}.
We keep track of the action on each interval because the last comparison of chains will require a small evaluation for every $M\in\M$.

\subsection{Moving parts of the profiles}
Suppose $(z_i)$ is a bounded sequence of successive finite block vectors.
Passing to a subsequence we have weak convergence $\Psi(z_i)\wk w$ in $\ell_2(\Gamma)$.
Cutting off a finite initial segment on which the convergence is in norm and then a tail of each selected profile gives successive finite intervals $B_i$ of $\Gamma$ with
\begin{equation}\label{moving}
 \xi_i=Q_{B_i}\Psi(z_i),\qquad \norm{\Psi(z_i)-w-\xi_i}_2\longrightarrow0 .
\end{equation}
Indeed, choose the preceding cut so that the tail of $w$ is small and then choose the next vector so that its initial error is small.
We may do this for finitely many sequences with the same cuts.
We may also include all ordinary coordinates of a prescribed sequence of successive supporting intervals in the corresponding $B_i$, by choosing each term after the preceding cut.

\begin{lemma}\label{vanish}
If $\Psi(z_i)$ converges in norm, its limit is zero.
\end{lemma}
\begin{proof}
The ordinary coordinates of $w$ vanish.
We can assume $z_i\ne0$ and write $m_i=\min\supp z_i$.
Fix $d$.
In each interval of a test in \eqref{rho} the first group with nonzero evaluation contributes at most $\norm{P_{I_l}z_i}$ before weighting.
Subsequent labels exceed $m_i$.
Since $\norm{\alpha_G}_\infty\le2^{-h}$ for label $h$, each later evaluation is bounded by
\[
       2^{-m_i}\sqrt{M}\norm{P_{I_l}z_i}
         +\norm{Q_{>M}\Psi(P_{I_l}z_i)}_2
\]
for any positive integer $M$. By \eqref{partial}, taking the two norms in \eqref{rho} gives
\[
 \rho_d(z_i)\le a_d\norm{z_i}
  +a_d d^{3/4}\big(2^{-m_i}\sqrt M\norm{z_i}+\norm{Q_{>M}\Psi(z_i)}_2\big).
\]
Let $i$ and then $M$ tend to infinity. Thus $w(\gamma_d)\le a_d\norm w_2$. Since $\norm\omega_2<1$ we have $w=0$.
\end{proof}

\begin{lemma}\label{short}
Assume \eqref{moving} and $\norm{z_i}\le B$ with $B>0$.
For each integer $k\ge1$ and $\eta>0$ there is a subsequence on which every $z=\sum_i t_i z_i$ with $\norm t_2\le1$ and $|\supp t|\le k$ satisfies
\begin{equation}\label{shortest}
 \Psi(z)\le\sum_i|t_i|\xi_i+\norm t_4 w+\norm z\,\omega+e,
       \qquad e\ge0,\quad \norm e_2\le\eta .
\end{equation}
If $\eta\le B/4$, then $\norm z\le3B$.
\end{lemma}
\begin{proof}
Fix $d$ and $\tau>0$.
Mark for $i$ all labels of $d$-chains admitting an $\alpha$ with $\ip{|\alpha|}{\Psi(z_i)}>\tau$.
The number of such labels is uniformly bounded.
In fact, choose $h_0$ with $4B^2 2^{-h_0}<\tau^2/2$.
For $m$ distinct marked labels above $h_0$, sum the absolute values of their witnessing coefficients and use \eqref{orth}.
Cauchy--Schwarz gives
\[
          m^2\tau^2 < B^2m+m^2\tau^2/2 .
\]
Add the ancestor labels of each marked label to its set.
The size increases by a factor at most $d$.
Pass to an infinite subsequence for which the sets have pairwise intersection equal to a fixed finite set.
To see this, if some element occurs infinitely often, keep those sets and remove that element, then use induction on the size bound.
Otherwise one can choose disjoint sets successively.
Pass to a tail whose block supports start beyond this common intersection.

In a test for $z$, assign each outer interval meeting a single term to that term.
At most $k-1$ intervals meet several terms.
In each of these keep separately the first group whose support meets a participating term in the interval.
Such groups contribute at most $a_d\norm z$ by \eqref{gbound} and \eqref{partial}.
Among the subsequent groups, evaluations $|g_G(P_{I_l}M_l z_i)|>\tau$ can occur for at most one index $i$ per interval.
Otherwise the earlier of two such labels would be in both enlarged sets, yet would exceed every element of their intersection.
The same argument applies to two terms tested by the same group.
The marking rule works for all $M_l$ by \eqref{gbound}.

Assign each mixed interval with an exceptional index to that index, retaining its contributions to all later groups.
On the intervals assigned to $i$ one can use the original chains and actions on $z_i$, discarding unused nonnegative summands.
The remaining small terms cost at most $\sqrt k\,\tau$ per group.
Consequently
\begin{equation}\label{fixedd}
 \rho_d(z)\le a_d\norm z+
 \left(\sum_i|t_i|^4\rho_d(z_i)^4\right)^{1/4}
             +a_d d^{3/4}k^{3/4}\tau .
\end{equation}
Choose $\delta>0$ with $(2k+1)\delta<\eta$ and a finite initial segment $J$ with $\norm{Q_{J^c}w}_2<\delta$.
On a tail the $B_i$ miss $J$ and $\Delta_i=|\Psi(z_i)-w-\xi_i|$ has norm less than $\delta$.
Use \eqref{fixedd} successively for the finitely many chain coordinates in $J$, with the last errors of combined norm less than $\delta$.
The fourth root there is bounded by the corresponding coordinate of $\norm t_4 w+\sum|t_i|\Delta_i$.
Ordinary coordinates follow by disjointness.
On $J^c$ use the triangle inequality, losing at most $kQ_{J^c}w$ and the same error from the $\Delta_i$.
This proves \eqref{shortest}.
Taking norms gives $\norm z\le 2B+\norm\omega_2\norm z+\eta$.
\end{proof}

\subsection{Simultaneous smallness on an orbit}
Let $x_i,y_i$ have norms at most one and be supported on the same successive intervals $I_i$.
Use \eqref{moving} for $x_i$ with intervals $B_i$.
Suppose there are functionals $\phi_i$ supported on $I_i$ and a constant $b>0$ such that
\begin{align}
 |\phi_i(z)|&\le\norm{Q_{B_i}\Psi(z)}_2,\qquad
 \phi_i(y_i)\ge4b,\qquad \phi_i(x_i)=0,\label{sep}\\
 u_i(a)&=\phi_i(R_a x_i),\qquad u_i\wk0\quad\text{in }H^* .\label{weakorbit}
\end{align}
We only assume weak convergence in \eqref{weakorbit}. In one application the norms of the $u_i$ are bounded away from zero.

\begin{lemma}\label{selection}
Given a label $h$ and $\zeta>0$, in any tail there exist nonnegative finitely supported coefficients $t_i$ with $\sum t_i^2=1$ and an available group $G$ of label $h$ supported on the interval hull of the $I_i$ used, such that, for $z=\sum t_ix_i$ and $\widehat z=\sum t_i y_i$,
\begin{equation}\label{groupest}
 \norm z\le9,\qquad g_G(\widehat z)>2b,\qquad
                \sup_{M\in\M}|g_G(Mz)|<\zeta .
\end{equation}
For any group $G'$ available with a different label $h'$ and any interval $I$,
\begin{equation}\label{different}
 \sup_{M\in\M}|g_{G'}(P_I Mz)|\le5\cdot2^{-\min(h,h')}.
\end{equation}
\end{lemma}
\begin{proof}
Choose $\delta>0$ with $\sqrt2\delta<\zeta/4$.
Thin the sequence so that $|\ip{u_i}{u_j}|<\delta^2$ for $i\ne j$ in the Hilbert space $H^*$.
Since $\norm{u_i}\le1$, for any prospective coefficients of $\ell_2$ norm one we have
\begin{equation}\label{hilbertaverage}
          \left\|\sum_i t_i^2 u_i\right\|^2\le\max_i t_i^2+\delta^2 .
\end{equation}

On the blocks of $I_i$ write
\[
 \phi_i=\sum_{\gamma\in B_i}\alpha_i(\gamma)f_{i,\gamma},
 \qquad \alpha_i\ge0,\qquad\norm{\alpha_i}_2\le1 ,
\]
where each $f_{i,\gamma}$ belongs to the closed absolutely convex hull of the corresponding available components restricted to $I_i$.
Indeed, the set of all these sums is compact, symmetric and convex.
Convexity follows by combining the nonnegative coefficients coordinatewise and then taking a convex combination of the component functionals at each coordinate.
Its support function is $\norm{Q_{B_i}\Psi(\cdot)}_2$ on that interval, so \eqref{sep} gives the representation.
Each component can be approximated by available ones supported on $I_i$, by interval stability and density of $\field$ in $\R$.

Extend the $\alpha_i$ by zero and put $\xi_i=Q_{B_i}\Psi(x_i)$. The probability vectors
\[
        \mu_i=\frac{\xi_i^2+\alpha_i^2}{\norm{\xi_i}_2^2+\norm{\alpha_i}_2^2}
\]
are successive. The denominator lies in $[16b^2,2]$ by testing on $y_i$. Write $q=q_h$ and take $0<e<1/8$ so small that
\[
 8e+3q^{-1/4}<2^{-h},\qquad 2e<\min\{b,\zeta/4\}.
\]
At each step of Lemma~\ref{coeff} require the segment length $k_l$ to satisfy $k_l^{-1/4}<e$ and $k_l\ge\delta^{-2}$.
First obtain the list length $L$ from that lemma.
Apply Lemma~\ref{short} to the remaining $x_i$ with $k=L$ and error $e$, then use the first $L$ retained probabilities for the selection.
Denote the selected segment by $J_l$.
This order matters because the supports of the retained probabilities may grow during passage to a subsequence.

For $z_l=k_l^{-1/2}\sum_{i\in J_l}x_i$ and $\bar\xi_l=k_l^{-1/2}\sum_{i\in J_l}\xi_i$, equation~\eqref{shortest} gives
\[
 \norm{z_l}\le3,\qquad
 \Psi(z_l)\le\bar\xi_l+3\omega+e_l,\qquad \norm{e_l}_2\le2e .
\]
Apply \eqref{moving} to the $z_l$ with new intervals $B_l'$.
On these intervals the profiles are bounded by $\bar\xi_l+\Delta_l$ with $\Delta_l=Q_{B_l'}(3\omega+e_l)$ of norm at most $3e$ on a tail.
Apply Lemma~\ref{short} again, now with $k=q$, error $e$ and bound $3$.
Take $q$ surviving indices $l\in J$ and form $z=q^{-1/2}\sum_{l\in J}z_l$.
Thus $t_i=(qk_l)^{-1/2}$ on the selected segments and zero elsewhere.
The $\Delta_l$ have disjoint supports, so
\begin{equation}\label{profile}
 \norm z\le9,\qquad
 \Psi(z)\le\sum_i t_i\xi_i+9\omega+e',\qquad
 \norm{e'}_2\le4e+3q^{-1/4}.
\end{equation}
Here the last term bounds the fixed profile in the second application of \eqref{shortest}.

For $\nu=\sum_i t_i^2\mu_i$ choose $c\in C_h$ by \eqref{coeffavg}.
By disjointness, both $\sum_i t_i\xi_i$ and $\bar\alpha=\sum_i t_i\alpha_i$ are bounded coordinatewise by $\sqrt{2\nu}$.
Thus their excess over $\sqrt2c$ is dominated by $d'=\sqrt2(\sqrt\nu-c)_+$, of norm at most $2e$.
In $\Phi=\sum_i t_i\phi_i$ truncate $\bar\alpha$ coordinatewise at $2c$.
Its norm was already at most one.
Before truncation $\Phi(\widehat z)\ge4b$ and $\Phi(z)=0$.
The block supports give
\[
              \Phi(R_a z)=\sum_i t_i^2 u_i(a).
\]
By \eqref{hilbertaverage} this has modulus at most $\sqrt2\delta$ throughout the unit ball of $H$.
For $M\in\M$ the loss on $Mz$ in the truncation is bounded by
\[
 \sum_i t_i\norm{Q_{B_i}d'}_2\norm{Q_{B_i}\Psi(Mx_i)}_2
             \le\norm{d'}_2\le2e.
\]
The same bound holds on $\widehat z$.
Approximate the truncated coefficients from below by nonnegative elements of $\field$ and the components in norm by available ones.
The error is uniform on the bounded orbit of $z$.
This gives an available group satisfying \eqref{groupest}.
Finally \eqref{profile} bounds the profile by $\sqrt2 c+9\omega+e''$ with $\norm{e''}_2\le6e+3q^{-1/4}<2^{-h}$.
Equations~\eqref{gbound} and \eqref{orth} give \eqref{different}, since $2\sqrt2+9/32+1<5$.
\end{proof}

\section{Determining the coefficient of an operator}\label{operators}

\begin{lemma}\label{contradiction}
Let $Y$ be a closed subspace of $E$ and let $T:Y\to E$ be bounded.
If $x_i,y_i$ satisfy the hypotheses of Lemma~\ref{selection}, there is no sequence $(v_i)$ in $Y$ with
\[
        \sum_i\big(\norm{v_i-x_i}+\norm{Tv_i-y_i}\big)<\infty .
\]
\end{lemma}
\begin{proof}
Fix $n\in\D$.
Use Lemma~\ref{selection} successively with $\zeta=1/n$, starting with a label in $H_n$ and using the prescribed code thereafter.
This gives an $n$-chain $(G_j)$ and pairs $z_j,\widehat z_j$ supported on successive interval hulls $J_j$.
Put $r_0=n$.
Choose $J_j$ starting at or beyond $r_{j-1}$ and then $r_j>r_{j-1}$ so that
\[
                 \left(\sum_{d>r_j}\rho_d(z_j)^2\right)^{1/2}<1/n .
\]
With $z=\sum_{j=1}^n z_j$ and $\widehat z=\sum_{j=1}^n\widehat z_j$, a single outer interval, the prescribed chain and the identity action give
\begin{equation}\label{longlower}
                    \norm{\widehat z}\ge2b n^{5/8}.
\end{equation}

We prove $\norm z=O(\sqrt n)$, tracking the action in the comparison of chains of \cite[\S4.3]{Xiang}.
For $r_{s-1}<d\le r_s$ partition the indices into $j<s$, $j=s,s+1$, and $j\ge s+2$, intersecting with $[1,n]$.
Put all terms in the third part if $d\le n$, and in the first if $d>r_n$.
In $\ell_2(d)$ the first sums cost at most one by the cuts.
The middle sums cost at most $9\sqrt{2n}$ by squaring, using that there are at most two terms for fixed $d$, and summing their squared profiles.

In the last part the prescribed labels are at least $\max(d,n)$, since for $j\ge2$ the label of $G_j$ exceeds $\max\supp g_{G_{j-1}}\ge r_{j-2}$.
For each $d$ take any test in \eqref{rho}.
The outer intervals meeting just one term of the last part contribute at most $(\sum_j\rho_d(z_j)^4)^{1/4}$ by grouping them according to that term.
Their total cost in $\ell_2(d)$ is at most $9\sqrt n$.
At most $n$ intervals meet several terms.
The first group meeting a term in each such interval contributes in total at most $a_d\norm z$ by \eqref{gbound} and \eqref{partial}, since the last part is an interval restriction.
All later labels in these intervals are at least $\max(d,n)$.

Expand the later group evaluations over the terms $z_j$. For pairs of unequal labels the cost at this $d$ is bounded by
\[
         5n^{5/4}d^{5/8}2^{-\max(d,n)}
\]
by \eqref{different}, allowing $n$ terms per group, $d$ groups per chain and $n$ mixed intervals.
The $\ell_2(d)$ norm of this bound is at most $5\sqrt6\,n^{5/4}2^{-n/2}$, since $\sum_{d\ge1}d^2 2^{-d}=6$.

Equal labels require $d=n$.
In each mixed interval the last match costs at most nine before the weight.
It determines the entire preceding string of original groups.
At most two $J_j$ are cut partially by that interval, each costing at most nine.
At each earlier full match the evaluation is $g_{G_j}(M_l z_j)$ and hence has modulus below $1/n$ by \eqref{groupest}.
This is where control of the entire orbit is needed.
Bounding the inner norm by the sum of moduli gives at most $28$ before weighting, hence $28n^{1/8}$ in all.
Including the ordinary coordinates gives
\[
 (1-\norm\omega_2)\norm z
 \le (18+9\sqrt2)\sqrt n+1+5\sqrt6\,n^{5/4}2^{-n/2}+28n^{1/8}.
\]
Every original index occurs at most once and has coefficient at most one.
Replacing $x_i,y_i$ by $v_i,Tv_i$ changes the two sums by bounded errors independent of $n$.
The resulting upper bound and \eqref{longlower} contradict boundedness of $T$ as $n\to\infty$ in $\D$.
\end{proof}

\begin{proposition}\label{rigidity}
Let $Y\subset E$ be a closed subspace containing all the $e_n$.
For every bounded $T:Y\to E$ there is a unique $(\lambda,a)\in\A_\theta$ such that $T-(\lambda I+R_a)|_Y$ is compact.
\end{proposition}
\begin{proof}
Write $P_{F_n}Te_n=(\lambda_n,b_n)$ on the free block, extending $b_n$ by zeros to $H$.
These pairs are bounded by \eqref{single}.
Along a subsequence $\lambda_n\to\lambda$ and $b_n\wk a$.
Set $S=T-(\lambda I+R_a)|_Y$.
We claim that $\norm{Se_n}\to0$ along this subsequence.

Otherwise, keep a subsequence on which the norms are bounded below.
Since $e_n\wk0$, we can approximate $Se_{n_i}$ with summable errors by restrictions $y_i$ to successive finite intervals containing the block $F_{n_i}$.
Indeed, after any preceding cut the initial projection of $Se_n$ tends to zero and the tail can be cut after choosing $n_i$.
If the part off $F_{n_i}$ fails to tend to zero, we can restrict further to either the part before that block or the part after it, obtaining $w_i$ of norm bounded below.
Use common auxiliary intervals in \eqref{moving} for $e_{n_i},y_i,w_i$.
Then $\norm{Q_{B_i}\Psi(w_i)}_2$ is bounded below on a tail.
Otherwise \eqref{moving} would yield norm convergence of a subsequence of the profiles, contradicting Lemma~\ref{vanish}.
Take a norming functional at $w_i$ for the seminorm $v\mapsto\norm{Q_{B_i}\Psi(v)}_2$, and compose it with restriction to the interval of $w_i$.
This functional is dominated by the same seminorm and vanishes on $e_{n_i}$ and every $R_c e_{n_i}$.
After a common scaling of the inputs and outputs to make their norms at most one, Lemma~\ref{contradiction} applied to $S$ gives a contradiction.

It remains to consider the case in which $\norm{b_{n_i}-p_{n_i}a}_2$ stays bounded below, since the scalar coordinates converge.
Use on $F_{n_i}$ the Euclidean functional in the direction of the normalized difference, zero on the scalar coordinate and on the other blocks.
Include the ordinary coordinate of $F_{n_i}$ in $B_i$.
The functional is dominated by that coordinate, and its evaluation at $y_i$ is bounded below.
The normalized differences extended by zero are weakly null in $H$, so \eqref{weakorbit} holds.
Another application of Lemma~\ref{contradiction} proves the claim.

We next show that $S$ is compact on all of $Y$.
Otherwise, by reflexivity, there exist bounded weakly null vectors $v_i\in Y$ with $\inf_i\norm{Sv_i}>0$.
After passing to a subsequence approximate $v_i,Sv_i$ by $x_i,y_i$ supported on a common interval $I_i$, with summable errors.
Choose a free block $F_{k_i}$ strictly beyond $I_i$ from the subsequence of the claim with $\norm{Se_{k_i}}<2^{-i}$.
Only then select the next pair, with its interval starting after $F_{k_i}$.

The interval hulls of $I_i$ and the extra block $F_{k_i}$ are successive.
Use \eqref{moving} simultaneously for $x_i+e_{k_i}$ and $y_i$ on these enlarged intervals, including the extra ordinary coordinate in $B_i$.
As above, we can choose $\psi_i$ supported on $I_i$, dominated by $\norm{Q_{B_i}\Psi(\cdot)}_2$, with $\psi_i(y_i)\ge c>0$.
On $F_{k_i}$ define
\[
           l_i(\mu,b)=\psi_i(\mu x_i+R_b x_i),
\]
where $b$ is extended by zeros, and extend $l_i$ by the free block projection.
Its norm on the original block is at most $\norm{x_i}$.
Hence
\[
        |(\psi_i-l_i)(z)|\le (1+\norm{x_i})\norm{Q_{B_i}\Psi(z)}_2.
\]
All levels meeting $x_i$ precede level $k_i$.
Hence $R_a x_i=R_{p_{k_i}a}x_i$ for every $a\in H$, so $l_i(R_a e_{k_i})=\psi_i(R_a x_i)$.
It follows that
\[
 (\psi_i-l_i)(x_i+e_{k_i})=0,\qquad
 (\psi_i-l_i)(R_a(x_i+e_{k_i}))=0,\qquad
 (\psi_i-l_i)(y_i)\ge c .
\]
Divide the functionals by $1+\sup_i\norm{x_i}$ and rescale both vector sequences by a common constant.
Apply Lemma~\ref{contradiction} to $S$ and the correspondingly scaled $v_i+e_{k_i}$, since the additional errors $\norm{Se_{k_i}}$ are summable.
This proves compactness.
Uniqueness follows by testing on $e_n$ in \eqref{action} and using \eqref{single}.
\end{proof}

\section{A subspace with reflexive operator space}\label{traces}

The free blocks determine the coefficient of an operator.
We now use the blocks $D_n$ to make each coordinate of that coefficient continuous for the weak star topology induced by the projective tensor product.
The trace argument follows \cite[\S\S4--5]{KL} and the constructions of Enflo \cite{Enflo} and Davie \cite{Davie}.

\subsection{The trace vectors}
Put $d_n=2^n$, $m_n=2^{4n}$ and $\eta_n=2^{-n/4}$.
We recall the matrix input from \cite[Lemma~5.1]{KL}.
For all $n\ge n_0$ choose sign matrices $A^n=(a^n_{ji})$ and $B^n=(b^n_{ji})$ of sizes $m_n\times d_n$ and $m_n\times d_{n-1}$, respectively.
The columns of the concatenation are mutually orthogonal.
Distinct rows of each matrix have inner product, divided by the number of columns, of modulus at most $\eta_n$.
Moreover,
\begin{equation}\label{adjacent}
 \left|d_n^{-1}\sum_{i=1}^{d_n}a^n_{ji}b^{n+1}_{ki}\right|\le\eta_n
                 \qquad(1\le j\le m_n,\ 1\le k\le m_{n+1}).
\end{equation}
For completeness, take each column to be an independent uniform character of $(\mathbb Z/2\mathbb Z)^{4n}$ multiplied by an independent uniform sign.
The collision probability at level $n$ is at most $(d_n+d_{n-1})^2/(2m_n)$.
For any fixed pair of distinct rows in one matrix, or any pair in \eqref{adjacent}, the products across columns are independent uniform signs.
The exponential bound $2\exp(-q u^2/2)$ for the absolute average of $q$ signs exceeding $u$ follows from $\cosh t\le e^{t^2/2}$.
The sum over $n$ of the collision bounds and
\[
             2(2m_n^2+m_nm_{n+1})\exp(-d_{n-1}\eta_n^2/2)
\]
converges. Take $n_0$ large enough that the tail is less than one.

Let $U_n:\ell_\infty^{m_n}\to D_n$ insert each coordinate into the scalar entry of the corresponding copy of $\A_{\theta,n}$.
Define
\begin{align*}
 z_{ni}&=U_n(a^n_{\cdot i})+U_{n+1}(b^{n+1}_{\cdot i}),\qquad 1\le i\le d_n,\\
 X&=\overline{\operatorname{span}}\{e_n,R_a e_n,z_{ni},R_a z_{ni}:
               n\ge n_0,\ 1\le i\le d_n,\ a\in H\}\subset E .
\end{align*}
Since $R_aR_b=R_{\theta ab}$ by \eqref{action} and $\theta ab\in H$, the space $X$ is invariant under every $R_a$.
It is separable, reflexive and infinite dimensional.
Proposition~\ref{rigidity}, applied to operators with range in $X$, gives the desired decomposition.
The remainder is compact into $X$ because $X$ is closed.
With $\pi_X$ denoting the Calkin quotient, testing on the weakly null $e_n$ gives
\begin{equation}\label{quotient}
 C_*^{-1}(|\lambda|+\norm a_2)\le
 \norm{\pi_X(\lambda I+R_a)}\le\norm{\lambda I+R_a}\le|\lambda|+\norm a_2 .
\end{equation}

\begin{proposition}\label{trace}
For every integer $r\ge0$ there exists $\tau_r\in X\widehat\otimes_\pi X^*$ annihilating $\K(X)$ with
\[
 \tau_0(\lambda I+R_a)=\lambda,\qquad
 \tau_r(\lambda I+R_a)=a_r\quad(r\ge1).
\]
\end{proposition}
\begin{proof}
Pair $z\otimes g$ with $T$ by $g(Tz)$.
Let $h^r_{nj}$ read the $r$th coordinate of the $j$th entry on $D_n$, where $r=0$ denotes its scalar coordinate.
We use its restriction to $X$, of norm at most one.
Fix $r$, put $n_r=\max\{n_0,r\}$ and take $n\ge n_r$.
On $X$ we have
\begin{equation}\label{dual}
 f^r_{ni}:=m_n^{-1}\sum_{j=1}^{m_n} a^n_{ji}h^r_{nj}
       =m_{n+1}^{-1}\sum_{j=1}^{m_{n+1}} b^{n+1}_{ji} h^r_{n+1,j}.
\end{equation}
Indeed both expressions vanish on the free blocks.
On $z_{ql}$ both equal $\delta_{nq}\delta_{il}$ for $r=0$ and zero otherwise.
On $R_a z_{ql}$ both are zero for $r=0$ and equal $\delta_{nq}\delta_{il}a_r$ otherwise.
These assertions follow from column orthogonality at levels $n,n+1$.
In particular only levels at which coordinate $r$ is already present enter the identity.

Set $\tau_n^r=d_n^{-1}\sum_i z_{ni}\otimes f^r_{ni}$. For $n>n_r$, using the two representations at the common level $n$ gives
\[
 \tau_n^r-\tau_{n-1}^r=m_n^{-1}\sum_{j=1}^{m_n}w_{nj}\otimes h^r_{nj},\qquad
 w_{nj}=d_n^{-1}\sum_i a^n_{ji}z_{ni}-d_{n-1}^{-1}\sum_i b^n_{ji}z_{n-1,i}.
\]
At level $n$ the $j$th entries cancel, and each other scalar entry has modulus at most $2\eta_n$.
At levels $n-1,n+1$ the bounds are $\eta_{n-1},\eta_n$ by \eqref{adjacent}.
All ideal entries are zero.
By \eqref{single},
\[
 \norm{w_{nj}}\le C_*(\eta_{n-1}+2\eta_n+\eta_n)
           =(3+2^{1/4})C_*\eta_n<5C_*\eta_n .
\]
The successive differences are summable in projective norm.
Write $\tau_r$ for the limit.
The $z_{ni}$ have norms at most $2C_*$ and are supported at levels $n,n+1$ of a shrinking decomposition.
Every choice $z_{n,i(n)}$ is therefore weakly null.
Choosing $i(n)$ to maximize $\norm{Kz_{ni}}$ gives $\max_i\norm{Kz_{ni}}\to0$ for every compact $K$.
Since $\norm{f^r_{ni}}\le1$, the limit annihilates $K$.
The evaluations just computed give the claimed coordinates.
\end{proof}

\subsection{Reflexivity and the scalar field}
\begin{proposition}\label{reflex}
The spaces $\K(X)$ and $\LL(X)$ are reflexive and separable.
\end{proposition}
\begin{proof}
Let $V=X\widehat\otimes_\pi X^*$, so $V^*=\LL(X)$ by reflexivity.
The restriction $J:V\to\K(X)^*$ maps the closed unit ball onto the closed unit ball by \cite[Lemma~4.1]{KL}.
To recall why, embed $\K(X)$ isometrically into the continuous functions on $B_X\times B_{X^*}$ with the weak topologies, by $K\mapsto((x,f)\mapsto f(Kx))$.
Compactness of $K$ gives continuity.
Extend a functional by Hahn--Banach and represent it by a measure $\mu$ of the same norm.
The Bochner integral $\int x\otimes f\,d\mu(x,f)$ represents the original functional with no increase of norm.
The integrand is bounded and strongly measurable since both factors are norm separable and the weak and norm Borel sets coincide.

Let $\iota:\K(X)\to\K(X)^{**}$ be the canonical embedding.
We have $J^*\iota(K)=K$ for every compact $K$.
Since $J$ maps the unit ball onto the unit ball, $J^*$ is an isometry onto $(\ker J)^\perp$.
All the tensors $\tau_r$ belong to $\ker J$.
By Proposition~\ref{trace} and the operator decomposition,
\[
 \K(X)\subseteq\operatorname{ran}J^*=(\ker J)^\perp
 \subseteq\bigcap_{r\ge0}\ker\tau_r=\K(X).
\]
Here $\tau_r$ acts on $\LL(X)$ by evaluation.
Injectivity of $J^*$ now implies that $\iota$ is onto.
This proves reflexivity of $\K(X)$ without any approximation hypothesis.
Equation~\eqref{quotient} gives a topological direct sum of $\K(X)$ and a copy of $\A_\theta$, both reflexive.
Finally $V$ is separable and its dual is reflexive, so $\LL(X)$ and its closed subspace $\K(X)$ are separable.
\end{proof}

The identification of $\operatorname{ran}J^*$ above keeps the subspace and the quotient distinct.
As Ostrovskii observed in connection with Baker's criterion \cite{Baker} (see \cite[p.~1]{Xiang}), for a closed subspace $A$ of a reflexive space $L$ the bipolar $A^{\perp\perp}$ identifies with $A$, while $(A^\perp)^*$ identifies with $L/A$.

For the complex case take the complexification of the real space just constructed with
\[
       \norm{x+iy}=\sup_{t\in\R}\norm{x\cos t-y\sin t}.
\]
On restricting a complex-linear operator to the real space, its real and imaginary parts give real operators $S,T$.
The original operator is uniquely $S_\C+iT_\C$, where the subscript denotes complexification.
It is compact precisely when both $S$ and $T$ are compact.
These correspondences are bounded in both directions.
Thus the complex operator space and its compact ideal are reflexive and separable.
Extending $a\mapsto R_a$ by complex linearity gives $R_aR_b=R_{\theta ab}$ by bilinearity, with the same real weights.
The real decomposition and its uniqueness applied to $S$ and $T$ give the complex decomposition and its uniqueness, with a bounded coefficient map.
This proves parts~(1) and~(2) of Theorem~\ref{main} over both fields.

For the spaces constructed here, write $X$ for the space over the chosen field and $\pi:\LL(X)\to\A_\theta$ for the coefficient map.
Recall that
\[
                    B_{(\lambda,a)}=\lambda I+R_a .
\]
Thus $\pi B=\Id_{\A_\theta}$ and $B$ is a bounded unital algebra homomorphism.

A Banach space has the \emph{compact approximation property} if the identity can be approximated uniformly on each compact set by compact operators.
The next consequence of reflexivity also follows from the Holub--Mujica theorem in the form stated in \cite[p.~1024]{DJM}.
We give a direct proof that produces a compact set witnessing the obstruction.

\begin{corollary}\label{obstruction}
For every infinite-dimensional complemented subspace $Z$ of $X$ there is a norm-null sequence $(z_n)$ in $Z$ such that
\[
       \inf_{K\in\K(Z)}\sup_n\norm{z_n-Kz_n}>0 .
\]
In particular, $Z$ fails the compact approximation property.
\end{corollary}
\begin{proof}
Extending operators on $Z$ by a fixed projection onto $Z$ and including their values in $X$ embeds $\LL(Z)$ isomorphically as a closed subspace of $\LL(X)$.
Thus $\LL(Z)$ is reflexive.
Since $Z$ is reflexive and $(Z\widehat\otimes_\pi Z^*)^*=\LL(Z)$, the tensor product is reflexive as well.
Separate $I_Z$ from $\K(Z)$ by a functional $\Phi\in\LL(Z)^*$ with $\Phi(I_Z)=1$ and $\Phi|_{\K(Z)}=0$.
We can write
\[
 \Phi(T)=\sum_n f_n(Tx_n),\qquad
 \sum_n\norm{x_n}\norm{f_n}<\infty ,
\]
by representing $\Phi$ as a projective tensor.
For $Z=X$ one can use the tensor $\tau_0$ of Proposition~\ref{trace}, complexified if necessary.
Remove zero terms and choose positive $a_n\to\infty$ so slowly that $\sum_n a_n\norm{x_n}\norm{f_n}<\infty$.
Setting $z_n=x_n/(a_n\norm{x_n})$ gives
\[
 |\Phi(T)|\le \left(\sum_n a_n\norm{x_n}\norm{f_n}\right)\sup_n\norm{Tz_n}.
\]
Apply the estimate to $I_Z-K$ and use $\Phi(I_Z-K)=1$.
The set $\{0\}\cup\{z_n:n\ge1\}$ is compact, which proves the last assertion.
\end{proof}

\section{Weak limits and equivalent norms}\label{geometry}

We first verify the geometric hypothesis of Theorem~\ref{criterion} for the spaces constructed above.
We then develop the tools for the general renorming argument.
The link between the two parts is the representation of elements of $\K(X)^\perp$ by weak limits of elementary tensors.

\subsection{Auxiliary norms}
\begin{lemma}\label{Q}
For the space $X$ constructed in Section~\ref{traces}, there are equivalent norms $p$ on $X$ and $p_\star$ on $X^*$ and a constant $\kappa>0$ such that, for $P=p,p_\star$,
\begin{equation}\label{uk}
 y_i\wk y\quad\Longrightarrow\quad
 \liminf_i P(y_i)^4\ge P(y)^4+\kappa\liminf_i P(y_i-y)^4.
\end{equation}
\end{lemma}
\begin{proof}
For the real ambient space $E$ use the given norm. On $E^*$ use
\[
      F(g)=\sup_{J_1<\cdots<J_m}
       \left(\sum_j\norm{P_{J_j}^*g}^4\right)^{1/4}
\]
over finite block intervals.
Then $\norm g\le F(g)\le C\norm g$.
The first inequality follows by using initial intervals.
For the second, test on unit vectors in the respective intervals and apply the upper estimate of \eqref{estimates} to their linear combinations with coefficients in the unit ball of $\ell_{4/3}^m$.
The restrictions are contractive.
Cutting down and concatenating the tests gives the lower $\ell_4$ estimate for successive dual blocks in $F$.
This is the interval construction used in \cite[\S5.1]{Xiang}.

In either space, denote the initial projection through block $m$ by $P_m$ and the norm by $P$.
For $y_i\wk y$, the lower estimate gives
\[
 P(y_i)^4\ge P(P_m y_i)^4+P((I-P_m)y_i)^4 .
\]
For fixed $m$ we have $P_m y_i\to P_m y$ in norm. The second summand can be estimated using
$P((I-P_m)y_i)\ge P(y_i-y)-P(P_m(y_i-y))-P((I-P_m)y)$.
Let $i$ and then $m$ tend to infinity. This proves \eqref{uk} on the ambient space and its dual with $\kappa=1$.

Restrict the primal norm to $X$ and use the quotient of $F$ under restriction to $X^*$.
Along a subsequence realizing the lower limit on the left lift the functionals with minimal $F$ norm, which is possible by reflexivity. A weakly convergent subsequence of the lifts has limit extending the prescribed limit.
The differences extend the differences, so \eqref{uk} passes to the quotient.

For the complexification, use first the fourth-power sum on two real copies, separately on the primal and dual spaces. A complex functional is identified with its real part, with inverse $l\mapsto l-i l(i\,\cdot)$.
These real isomorphisms preserve weak convergence. The fourth-power sum inherits \eqref{uk} by passing to a subsequence realizing the lower limit on the left, extracting limits of the two component distances and adding the real inequalities.
Replace each auxiliary real norm $P_0$ by $P(y)=\max_{|\alpha|=1}P_0(\alpha y)$.
Fix a phase attaining the maximum at $y$ and apply \eqref{uk} to the rotated sequence.
Uniform equivalence of the rotated norms gives the assertion with a positive constant.
\end{proof}

We now let $X$ be any nonzero separable Banach space with $\LL(X)$ reflexive and with auxiliary norms satisfying \eqref{uk}.
Rank-one operators give an isomorphic embedding of $X$ into $\LL(X)$, so $X$ is reflexive. In particular $X^*$ is separable.
The separable space $V=X\widehat\otimes_\pi X^*$ has dual $\LL(X)$, hence is reflexive. It follows that $\LL(X)$ is separable and that $V$ identifies canonically with $\LL(X)^*$ via $x\otimes f\mapsto[x,f]$.
We do not require $p_\star$ to equal $p^*$.
For any norm $D$ the notation $D^*$ always means its dual norm.
Write $\norm T_D$ for the corresponding operator norm.
The space of equivalent norms with metric $d$ is complete by uniform convergence of the logarithms on the $p$-unit sphere.
Duality is an isometry onto the space of equivalent norms on $X^*$ by reflexivity.

\begin{lemma}\label{generic}
There is a dense $G_\delta$ set of norms $N$ with the following two properties.
Both properties also hold on $X^*$ with $N^*,p_\star$ in place of $N,p$.
\begin{enumerate}
\item If $N(u_i),N(v_i)\le1+o(1)$ and $N((u_i+v_i)/2)\to1$, then
\begin{equation}\label{mid}
 u_i-v_i\wk0,\qquad p(Lu_i)-p(Lv_i)\longrightarrow0\quad(L\in\LL(X)).
\end{equation}
\item For each $r>0$ there is $\sigma>0$ such that if $u_i\wk u$, $\limsup N(u_i)\le1$ and $\liminf p(u_i-u)\ge r$, then $N(u)\le1-\sigma$.
\end{enumerate}
\end{lemma}
\begin{proof}
Given $D$ and $g\in X^*$, approximate $D$ by the norms $G(z)^2=D(z)^2+\tau|g(z)|^2$ with $\tau>0$. Then
\[
 \tfrac12(G(u)^2+G(v)^2)-G((u+v)/2)^2\ge\tfrac{\tau}{4}|g(u-v)|^2.
\]
Replacing $|g(z)|$ by $p(Lz)$ gives the same inequality with the square of $p(Lu)-p(Lv)$ on the right, by the triangle inequality.
For either test and any integer $k\ge1$ there is a uniform midpoint deficit on $B_G$ when the test has modulus at least $1/(2k)$.
By scaling, every sufficiently close norm has a uniform deficit on its ball at threshold $1/k$.
Take the union of these neighborhoods as $D$ and $\tau$ vary.
Intersect these open dense sets over $k$ and countable dense families of $g$ and $L$.
Boundedness and rescaling give \eqref{mid}.
Taking constant sequences shows that the resulting norm is strictly convex.

For the second assertion use $G^4=D^4+\tau p^4$.
By weak lower semicontinuity and \eqref{uk}, if $d(N,G)<\rho$ the hypotheses imply
\[
           N(u)^4\le e^{4\rho}(e^{4\rho}-\tau\kappa r^4).
\]
For fixed $r$ choose $\rho$ so that this bound is less than one. A negative bound means the hypotheses cannot hold.
Take unions as before and intersect for $r=1/k$.
Repeat on the dual, using separability of $\LL(X^*)$ by adjunction, and pull the dense $G_\delta$ set back by duality.
\end{proof}

\subsection{Excluding contact with the input}
An element of $\T=\{\alpha\in\F:|\alpha|=1\}$ will be called a phase.

We first isolate a consequence of reflexivity of the full operator space.
It applies independently of the multiplication in the Calkin algebra.

\begin{lemma}\label{decay}
Let $Y$ be a real or complex Banach space such that $\LL(Y)$ is reflexive.
If $T\in\LL(Y)$ has norm one and fails to attain its norm, then its spectral radius is strictly less than one.
In particular $\norm{T^k}\to0$.
\end{lemma}
\begin{proof}
In the real case use the complexification with the supremum norm of Section~\ref{traces}.
The complexified operator has the same norm, and the space of complex-linear operators is reflexive by the real and imaginary part decomposition.
Write $S$ for the resulting complex operator, taking $S=T$ in the complex case.

If the spectral radius equals one, take $\mu\in\sigma(S)$ with $|\mu|=1$ and put $A=\bar\mu S$.
The averages $C_m=m^{-1}\sum_{k=0}^{m-1}A^k$ are bounded in the reflexive operator space.
Pass to a weakly convergent subsequence with limit $P$.
Since $1\in\sigma(A)$, every polynomial $q$ with $q(1)=1$ satisfies $\norm{q(A)}\ge1$ by polynomial spectral mapping.
This applies to every convex combination of the $C_m$.
Mazur's lemma therefore gives $\norm P\ge1$.
Also $(I-A)C_m=(I-A^m)/m\to0$ in norm, so $AP=P$.

Choose a nonzero $y$ in the range of $P$.
Then $Sy=\mu y$.
Choose integers $n_j\to\infty$ with $\mu^{n_j}\to1$, which exist by compactness of the unit circle, taking differences of widely separated indices of a convergent subsequence of the powers.
Thus $S^{n_j}y\to y$.
In the real case take a nonzero real or imaginary part $x$ of $y$, and in the complex case take $x=y$.
Then $T^{n_j}x\to x$ and
\[
       \norm{T^{n_j}x}\le\norm{Tx}\le\norm x .
\]
This gives norm attainment, a contradiction. The last assertion follows from the spectral radius formula.
\end{proof}

\begin{lemma}\label{contact}
Let $N$ have the properties of Lemma~\ref{generic}.
If $\norm T_N=1$ and $T$ fails to attain its norm, there are $\beta,\delta>0$ such that
\begin{equation}\label{contactgap}
 N(z),N^*(g)\le1+\beta,\qquad \Rea g(Tz)\ge1-\beta
          \quad\Longrightarrow\quad |g(z)|\le1-\delta .
\end{equation}
\end{lemma}
\begin{proof}
Otherwise there are sequences with $N(z_i),N^*(g_i)\le1+o(1)$, $g_i(Tz_i)\to1$ and $|g_i(z_i)|\to1$.
After taking a subsequence and replacing $z_i,T$ by $\alpha z_i,\bar\alpha T$ for a fixed phase $\alpha$, we may suppose $g_i(z_i)\to1$.
The common test $g_i$ gives the midpoint hypothesis for $z_i,Tz_i$.
For each fixed $j\ge1$, apply \eqref{mid} with $L=T^k$ and sum over $0\le k<j$ to obtain
\[
             p(T^jz_i)-p(z_i)\longrightarrow0.
\]
By Lemma~\ref{decay} and norm equivalence, we can fix $j$ with $\norm{T^j}_p<1/2$.
This contradicts $\liminf_i p(z_i)>0$, which follows from $N(z_i)\to1$.
\end{proof}

\subsection{Weak limits of elementary tensors}
Let $\mathcal W(X)$ be the set of weak limits in $\LL(X)^*$ of sequences $[x_i,f_i]$ with $x_i\wk0$ in $X$ and $f_i\wk0$ in $X^*$.
The next lemma turns the qualitative assumption \eqref{tensorcondition} into uniform bounds.
It requires only separability of $X$ and reflexivity of $\LL(X)$.

\begin{lemma}\label{uniform}
The set $\mathcal W(X)$ is a norm-dense linear subspace of $\K(X)^\perp$, and
\[
 \operatorname{Seq}_w(\mathcal E_X)=\mathcal E_X+\mathcal W(X),\qquad
 \operatorname{Seq}_w(\mathcal E_X)\cap\K(X)^\perp=\mathcal W(X).
\]
Here the first sum is a sum of sets.
If \eqref{tensorcondition} holds, then $\mathcal W(X)=\K(X)^\perp$ and there is a constant $C$ such that every $\Phi\in\K(X)^\perp$ admits a representation
\[
 [x_i,f_i]\wk\Phi,\qquad x_i\wk0,\quad f_i\wk0,\quad
 \max\{p(x_i),p_\star(f_i)\}\le C\sqrt{\norm\Phi}.
\]
\end{lemma}
\begin{proof}
Compactness gives $\mathcal W(X)\subseteq\K(X)^\perp$.
If $[x_i,f_i]\wk\Phi$, then the products $p(x_i)p^*(f_i)=\norm{[x_i,f_i]}$ are bounded, where the norm on $\LL(X)^*$ is dual to $\norm{\cdot}_p$.
Rescale to make the two factors in the product equal, taking both vectors to be zero for a zero tensor.
On a subsequence $x_i\wk x$ and $f_i\wk f$. Expanding gives
\[
 [x_i-x,f_i-f]\wk\Phi-[x,f].
\]
Conversely, adding $x$ and $f$ to the factors of a sequence realizing an element of $\mathcal W(X)$ adds $[x,f]$ to its weak limit.
If $\Phi$ annihilates the compact operators, then $[x,f]$ annihilates the rank-one operators, so $x=0$ or $f=0$. This proves both identities.

For $n\ge1$ let $D_n$ consist of the elements of $\mathcal W(X)$ with a representation satisfying $p(x_i),p_\star(f_i)\le n$ for every $i$.
Fix norm-dense sequences in the unit balls of $X^*,X$ and $\LL(X)$ and denote the operator sequence by $(T_a)$.
Each $D_n$ is norm closed. Indeed, if $\Phi_j\in D_n$ and $\Phi_j\to\Phi$ in norm, choose one term of a representation of $\Phi_j$ whose factors have modulus less than $1/j$ on the first $j$ respective tests and whose evaluation differs from $\Phi_j$ by less than $1/j$ on $T_1,\ldots,T_j$.
The uniform bounds, density and reflexivity give the required three weak convergences.

We claim that $D_n-D_n\subseteq D_{2n}$.
For representations $[x_i,f_i]$ and $[y_j,g_j]$, choose $j(i)$ strictly increasing so that
\[
 |f_i(T_a y_{j(i)})|+|g_{j(i)}(T_a x_i)|<1/i\qquad(a\le i).
\]
This is possible by weak nullity for fixed $i$. By density the two cross terms tend to zero on every fixed operator.
Thus $[x_i+y_{j(i)},f_i-g_{j(i)}]$ realizes the difference.
Since every weakly null sequence is bounded and scalar multiplication preserves realizability, $\mathcal W(X)=\bigcup_n D_n$ is linear.

To prove density, take $T\notin\K(X)$. Choose a bounded sequence with uniformly separated images under $T$. Pass to a weakly convergent subsequence and subtract its weak limit.
After discarding at most one term we have $z_i\wk0$ and $p(Tz_i)\ge a>0$.
Choose $p^*(g_i)=1$ with $g_i(Tz_i)=p(Tz_i)$, and pass to a subsequence with $g_i\wk g$.
By reflexivity a subsequence of $[z_i,g_i-g]$ has a weak limit in $\mathcal W(X)$ whose real part at $T$ is at least $a$.
Thus the preannihilator of $\mathcal W(X)$ is $\K(X)$.
Reflexivity of $\LL(X)$ and Hahn--Banach give norm density in $\K(X)^\perp$.

Finally, under \eqref{tensorcondition} the second identity gives $\K(X)^\perp=\bigcup_n D_n$.
By the Baire category theorem some $D_n$ contains a relative open ball of radius $r>0$.
Taking differences shows that $D_{2n}$ contains the open ball of radius $r$ about zero in $\K(X)^\perp$.
For $\Phi\ne0$ represent $r\Phi/(2\norm\Phi)$ there and multiply both factors by $\sqrt{2\norm\Phi/r}$.
The zero functional has the zero representation.
\end{proof}

\subsection{The tensor condition for the constructed spaces}
To relate tensor limits to the quotient, let $\pi:\LL(X)\to\QQ$ be a bounded linear surjection with kernel $\K(X)$ and let $B:\QQ\to\LL(X)$ be a bounded linear section.
We write $B_u=B(u)$ and set
\[
             b(z,g)(u)=g(B_u z)\qquad (z\in X,\ g\in X^*,\ u\in\QQ).
\]
When $\QQ$ is Hilbertian, fix an equivalent Hilbert norm and denote it and its dual norm by $|\cdot|$.
Since $\pi B=\Id_{\QQ}$, the range of $\pi^*$ is $\K(X)^\perp$ and $\pi^*B^*$ is a bounded projection onto this range.
Indeed $\Phi(T)=\Phi(B_{\pi T})$ for $\Phi\in\K(X)^\perp$.
If $z_i\wk x$, $g_i\wk f$ and $b(z_i,g_i)\wk c$ in $\QQ^*$, then
\begin{equation}\label{eval}
 [z_i,g_i]\wk [x,f]+\pi^*(c-b(x,f))\qquad\text{in }\LL(X)^* .
\end{equation}
To see this, evaluate at $T=B_u+K$ and use $Kz_i\to Kx$ in norm.
Pointwise convergence is weak convergence here by reflexivity of $\LL(X)$.

For the scalar-plus-compact example of \cite[Theorem~5.1]{KLtensor}, $\mathcal W(X)$ is one dimensional.
For the spaces of Section~\ref{traces} we take $\QQ=\A_\theta$ with the Hilbert norm of $\F\oplus_2 H$, the coefficient map $\pi$ and the section $B_{(\lambda,a)}=\lambda I+R_a$.

\begin{corollary}\label{tensorlimits}
For the spaces of Theorem~\ref{main} over either field,
\[
 \mathcal W(X)=\pi^*(\A_\theta^*)=\K(X)^\perp,\qquad
 \operatorname{Seq}_w(\mathcal E_X)=\mathcal E_X+\K(X)^\perp .
\]
In particular $\mathcal W(X)$ is a complemented subspace of $X\widehat\otimes_\pi X^*$ isomorphic to $\ell_2$.
\end{corollary}
\begin{proof}
Fix $q\in\A_\theta^*$. For each free block $F_k$, let $e_k$ be its unit and let $\psi_k(q)$ be the restriction of $q$ to $\F\oplus\ell_2^k$ composed with the projection onto $F_k$.
The block estimates, also valid up to a fixed constant after complexification, give
\[
 p(e_k)\le C,\qquad p_\star(\psi_k(q))\le C|q|.
\]
For fixed $z\in X$ and $g\in X^*$, extend $g$ to a functional $\widetilde g$ on the ambient space.
Then
\[
 |b(z,\psi_k(q))|\le C|q|\norm{P_{F_k}z},\qquad
 |b(e_k,g)|\le C\norm{P_{F_k}^*\widetilde g}.
\]
Both bounds tend to zero by the block expansion and its shrinking property.
Evaluating at the unit gives $e_k\wk0$ and $\psi_k(q)\wk0$ by reflexivity.
The same estimate gives $\psi_k(q_k)\wk0$ for every bounded sequence $(q_k)$.
By block preservation, $b(e_k,\psi_l(q))=0$ for $k\ne l$. By \eqref{action}, $b(e_k,\psi_k(q))$ is the truncation of $q$ and converges to $q$ in norm for each fixed $q$.
Hence \eqref{eval} gives $[e_k,\psi_k(q)]\wk\pi^*q$.
The result follows from Lemma~\ref{uniform} and the projection described above.
\end{proof}

\section{Perturbing the two unit balls}\label{samples}

From here to the end of Section~\ref{finish} we work under the hypotheses of Theorem~\ref{criterion}.
We write $\pi:\LL(X)\to\QQ$ for the quotient map, allowing an isomorphic identification of the quotient with any Hilbertian space $\QQ$. Fix a bounded linear section $B$ and use the notation of Section~\ref{geometry}.
The constants may depend on these choices and the auxiliary norms.

Fix an equivalent norm $D$ and a rational $0<\eta<1/8$. Throughout this section take $s>0$ sufficiently small and put
\begin{equation}\label{scales}
                  t=s^2,\qquad h=s^6,\qquad \eps=s^{50}.
\end{equation}
The constants in the estimates are uniform when $d(D,p)$ is bounded and $\eta$ is fixed.
Errors in vectors and functionals are measured with $p,p_\star$, and errors in evaluations on $\LL(X)$ with the dual of $\norm{\cdot}_p$.
We adapt the two scales of approximation from \cite[\S2]{Xiang}.
The use of weak limits in the dual of the quotient requires a distinction between a total evaluation $c$ and its difference from $b(x,f)$.

\subsection{The parameter space}
Let $\PP=\PP(D,\eta)$ consist of the triples $(x,f,c)\in X\times X^*\times\QQ^*$ such that $D(x),D^*(f)\le1-\eta$ and there exist $Z_i\in B_D$, $F_i\in B_{D^*}$ with
\begin{equation}\label{wit}
 Z_i\wk x,\quad F_i\wk f,\quad b(Z_i,F_i)\wk c,\qquad |F_i(Z_i)|\le1-\eta.
\end{equation}
Here $B_D$ is the closed unit ball for $D$.
The set $\PP(D,\eta)$ is compact metrizable in the product of the three weak topologies.
Indeed the relevant bounded balls are weakly compact metrizable, and a diagonal choice of witnesses gives closedness, since the norm bounds on $x,f$ pass to weak limits.
Also $(\alpha x,\beta f,\alpha\beta c)\in\PP$ for all phases $\alpha,\beta$.

On the same set use the stronger distance
\[
 \rho((x,f,c),(x',f',c'))=p(x-x')+p_\star(f-f')+|c-c'| .
\]
Choose a dense sequence for $\rho$ and assign each point to the first center at distance less than $h$.
Call the sets so obtained cells, indexed by their centers.
In each nonempty cell choose a countable $\eps$-net of points of that cell, called its fine centers.
We use the following consequence of assigning points to the first available center.
If $p_i$ are points with cell indices tending to infinity and $p_0\in\PP$ is fixed, then
\begin{equation}\label{away}
                        \rho(p_i,p_0)\ge h/2\quad\text{eventually}.
\end{equation}
Indeed a center at distance less than $h/2$ from $p_0$ would otherwise capture $p_i$ at a bounded index.

\subsection{One finite list for each cell}
Choose norm-dense sequences in the unit balls of $X^*,X$ and $\LL(X)$ for the norms $p^*,p$ and $\norm{\cdot}_p$, respectively.
We use the first two sequences to test vectors and functionals for weak convergence.
Denote the third by $(T_a)$ and put
\[
      \Gamma_m(\Phi)=\max_{1\le a\le m}|\Phi(T_a)|
                        \qquad(\Phi\in\LL(X)^*).
\]
If $(\Phi_i)$ is bounded, $m_i\to\infty$ and $\Gamma_{m_i}(\Phi_i)\to0$, then $\Phi_i\wk0$ by density and reflexivity. In particular $B^*\Phi_i\wk0$ in $\QQ^*$.

For a cell of index $m$ write its original center as $(x_0,f_0,c_0)$ and set $d_0=c_0-b(x_0,f_0)$.
From a witnessing sequence in \eqref{wit} take pairs $(Z_j,F_j)$ and put $u_j=Z_j-x_0$, $v_j=F_j-f_0$.
Then $u_j,v_j$ are weakly null, $b(u_j,v_j)\wk d_0$ and $[u_j,v_j]\wk\pi^*d_0$ by \eqref{eval}.

Process the cells in order.
Within the current cell take a subsequence on which $u_j,v_j$ have modulus less than $1/m$ on the first $m$ respective tests and $\Gamma_m$ is less than $1/m$ on each of
\begin{equation}\label{tests}
 [u_j,v_j]-\pi^*d_0,\quad [x_0,v_j],\quad [u_j,f_0],\quad
 [u_j,v_l],\quad [u_l,v_j]\qquad(l<j).
\end{equation}
When choosing a new sample, impose the last two tests also against each sample retained from any earlier cell. Previously chosen samples are never retested against each other.
Impose in addition
\begin{equation}\label{gap}
                 |F_j(Z_l)|\le1-\eta/2
\end{equation}
for any two selected samples, including different cells and either order.
For the same sample this follows from \eqref{wit}.
For each new sample there are finitely many previous choices.
Its two weak limits have norms at most $1-\eta$ in the respective old norms, so the two cross evaluations with each earlier sample satisfy \eqref{gap} on a tail.
The tests in \eqref{tests} impose only finitely many further conditions at that choice.

Use Mazur's lemma on the product to retain a common finite convex average, denoted by a bar, with
\begin{equation}\label{mazur}
       p(\bar u)<\eps,\qquad p_\star(\bar v)<\eps,\qquad
       \left\|\overline{[u_j,v_j]}-\pi^*d_0\right\|<\eps .
\end{equation}
Discard the remaining terms before passing to the next cell.
This finite list serves all fine centers in the cell.
As $m$ tends to infinity, the errors in \eqref{tests} tend to zero on every fixed test, uniformly in the retained choices, by boundedness and density.
For different cells use the tests imposed at the larger index.

\subsection{Choosing the corrections}
For a fine center $(x,f,c)$ in the cell and a retained sample $j$, put
\begin{align*}
 \ell&=\sqrt{1-t^2},\qquad z_j=x+\ell u_j,\qquad g_j=f+\ell v_j,\qquad d_1=c-b(x,f),\\
 q_j&=d_1-\ell^2d_0-\ell b(x-x_0,v_j)-\ell b(u_j,f-f_0).
\end{align*}
Then $q_j=t^2d_0+O(h)$ in norm. Direct expansion gives
\begin{equation}\label{err}
 b(z_j,g_j)+q_j-c
  =\ell^2\big(b(u_j,v_j)-d_0\big)+\ell b(x_0,v_j)+\ell b(u_j,f_0).
\end{equation}
The right side tends weakly to zero as the cell index tends to infinity. Indeed, apply $B^*$ to the first three expressions in \eqref{tests} and use $B^*\pi^*=\Id_{\QQ^*}$.
The subtraction of the two cross terms in $q_j$ removes an error of order $h$ that would be too large for the last comparison.
The value $b(u_j,v_j)-d_0$ itself need not be small in norm.

For each fixed fine center, \eqref{mazur} and bilinearity give
\begin{equation}\label{average}
 \overline{[z_j,g_j]}+\pi^*\bar q
       =[x,f]+\pi^*d_1+O(\eps).
\end{equation}
Indeed the first average equals $[x,f]+\ell^2\pi^*d_0+O(\eps)$, and $\bar q=d_1-\ell^2d_0+O(\eps)$.
Here and below the average in $j$ uses the coefficients of \eqref{mazur}.

We now choose a countable family of corrections. For each triple consisting of a cell $m$, a fine center in that cell and a retained sample $j$, set $\xi=q_j/t^2$.
The bound $q_j=t^2d_0+O(h)$ and $h=o(t^2)$ give a uniform bound on $|\xi|$.
By \eqref{tensorcondition} and Lemma~\ref{uniform}, for this triple there is a sequence of pairs $(e,\psi)$ with both factors weakly null and $[e,\psi]\wk\pi^*\xi$. All these sequences can be chosen with the same bound on $p(e)$ and $p_\star(\psi)$.
The sequence itself may depend on the triple.

Assign to each triple an infinite subset of $\N$, pairwise disjoint for distinct triples. This is possible by countability.
Process the assigned integers $k$ in increasing order. For the triple indexed by $k$ put $r_k=\max\{m,k\}$. Choose a pair $(e_k,\psi_k)$ sufficiently far along its sequence so that both factors have modulus less than $1/r_k$ on their first $r_k$ respective tests and
\begin{equation}\label{freeerrors}
 \begin{aligned}
 \Gamma_{r_k}(\Phi)<1/r_k\quad\text{for }\Phi\in
 \big\{&[e_k,\psi_k]-\pi^*\xi,\ [z_j,\psi_k],\ [e_k,g_j],\\
       &[e_k,\psi_l],\ [e_l,\psi_k]\ \ (l<k)\big\}.
 \end{aligned}
\end{equation}
Here $l$ in the last line ranges over previously assigned indices. All samples and corrections retain their indices even if their values coincide.
Each choice imposes only finitely many conditions. In the cross terms one factor is already fixed, so the weak convergences for the current triple suffice.
In particular, for any two distinct indices from a common cell $m$, both cross evaluations are small in $\Gamma_m$, regardless of their order of selection.
The integer $k$ records an occurrence of a pair, even if another occurrence has the same values.

Define
\begin{equation}\label{correct}
             Z'_{jk}=z_j+t e_k,\qquad F'_{jk}=g_j+t\psi_k .
\end{equation}
For the triple associated with $k$ put
\[
 H_{jk}=[Z'_{jk},F'_{jk}]-[z_j,g_j]-\pi^*q_j
       =t[z_j,\psi_k]+t[e_k,g_j]+t^2([e_k,\psi_k]-\pi^*\xi).
\]
The family is bounded and $\Gamma_{r_k}(H_{jk})\le (2t+t^2)/r_k$.
For a fixed triple, as $k$ tends to infinity through its assigned set, $H_{jk}\wk0$.
By Mazur's lemma retain a finite convex average in $k$ of norm less than $\eps$.
By \eqref{average} the resulting double average of $[Z'_{jk},F'_{jk}]$ approximates $[x,f]+\pi^*d_1$ in norm with error $O(\eps)$.

There is also a conclusion for individual pairs when the triple varies. Along any sequence with cell indices tending to infinity, $r_k\ge m$ yields $e_k\wk0$, $\psi_k\wk0$ and $H_{jk}\wk0$.
Since $B^*[z,g]=b(z,g)$ and $B^*\pi^*=\Id_{\QQ^*}$, applying $B^*$ to $H_{jk}$ and using \eqref{err} gives
\begin{equation}\label{individual}
                   b(Z'_{jk},F'_{jk})-c\wk0 .
\end{equation}
This assertion uses only weak convergence. The norm estimate for the double average will serve a different purpose in Lemma~\ref{weighted}.

\subsection{The weight on the quotient}
Fix $M=C_0(1+e^{d(D,p)})^2$ with $C_0>1$ chosen so that $M$ exceeds twice the bounds of $p(x),p_\star(f),|c|$ on $\PP$.
The same $C_0$ works for every $D$ by boundedness of $b$ and equivalence of $p_\star$ and $p^*$.
Set
\begin{align}
 L(x,c)&=1+s(2-p(x)^4/M^4)-s^2|c|^2/M^2,\label{weights}\\
 L_*(f)&=1+s(2-p_\star(f)^4/M^4).\notag
\end{align}
Both weights lie between $1+s$ and $1+2s$ for $s$ small.
We put the quadratic term on $c$ because it is a weak coordinate of the compact space $\PP$.
The map $(x,f,c)\mapsto c-b(x,f)$ need not be weakly continuous.

Let $R$ consist of all $L(x,c)Z'_{jk}$ retained above and their phase multiples.
Let $S$ consist of the corresponding $L_*(f)F'_{jk}$ and their phase multiples.
Write $A^\circ$ for the absolute polar and $\absc$ for the norm-closed absolutely convex hull.
Define $G$ by
\begin{equation}\label{ball}
                    B_G=\absc(B_D\cup R)\cap S^\circ .
\end{equation}
The corrected points before weighting differ from the original samples by $O(t)$, up to phases.
After weighting the errors are $O(s)$.
Thus $d(G,D)=O(s)$ since $R,S$ lie in the respective old balls dilated by $1+O(s)$.
In particular the right side of \eqref{ball} is the unit ball of an equivalent norm.
By \eqref{gap}, for sufficiently small $s$ every pair in $R\times S$ has absolute evaluation at most one.
Hence
\begin{equation}\label{inclusions}
 R\subset B_G,\qquad S\subset B_{G^*},\qquad
 B_G\subset\absc(B_D\cup R),\qquad B_{G^*}\subset\absc(B_{D^*}\cup S).
\end{equation}
The last inclusion follows by polarizing $B_D\cap S^\circ\subset B_G$ and using reflexivity.

\begin{lemma}\label{weighted}
For every $(x,f,c)\in\PP$ and $T=B_u+K$, $K$ compact, one has
\begin{equation}\label{ineq}
 L(x,c)L_*(f)\Rea\big(f(Tx)+(c-b(x,f))(u)\big)
                     \le\norm T_G+C\eps\norm T_p .
\end{equation}
\end{lemma}
\begin{proof}
At a fine center test the double average following \eqref{correct} on $T$.
The weights are constant in both averages and each weighted pair lies in the balls in \eqref{inclusions}.
This proves the estimate at that center.
The expression inside the real part equals $f(Kx)+c(u)$. Since $u=\pi T$ and $K=T-B_{\pi T}$, both $|u|$ and $\norm K_p$ are bounded by $C\norm T_p$. Thus for $T\ne0$ the left side divided by $\norm T_p$ is uniformly Lipschitz for $\rho$ on the bounded set of triples.
Use the fine net within each cell.
\end{proof}

\section{Universal norm attainment}\label{finish}
For each rational $0<\eta<1/8$ and integer $j\ge1$, take the union of the open balls of radius $\eps=s^{50}$ about the norms $G$ constructed in Section~\ref{samples}, over all initial norms $D$ and all sufficiently small $s<1/j$ with $d(G,D)<1/j$.
This union is dense because $G\to D$ as $s\downarrow0$ for every $D$.
Intersect these open dense sets over $j,\eta$ and with the dense $G_\delta$ of Lemma~\ref{generic}.
Fix a norm $N$ in the intersection.
For each allowed $\eta$ there is a sequence of constructions, called steps below, with
\begin{equation}\label{steps}
              s\to0,\qquad D\to N,\qquad d(G,N)<\eps .
\end{equation}
In particular $\norm T_G\le e^{2\eps}\norm T_N$.
The norms $N$ and $N^*$ are strictly convex by Lemma~\ref{generic}.
We chose $N$ before specifying any operator.
We now prove that every operator attains its norm for this $N$.

There are two successive comparisons.
The first identifies the cell and the sample of a pair of generators up to errors that vanish as $s\to0$.
Once the correction indices agree, we evaluate the matched pairs directly. This removes the error of order $t$ and permits the second comparison at the much smaller scale $\eps$.
Throughout, we first pass to the limit in the sequence index within a fixed step, and only afterwards let $s$ tend to zero.

\subsection{Selecting the two generators}
Suppose to the contrary that $\norm T_N=1$ and $T=B_u+K$ does not attain its norm.
Choose $N(z_i)=N^*(g_i)=1$ with $\Rea g_i(Tz_i)\to1$ and take a subsequence with $g_i\wk f$.
We have $N^*(f)<1$.
Otherwise Lemma~\ref{generic}(2) would give norm convergence of $g_i$ to $f$.
Then $N^*(T^*f)=1$, and reflexivity would give a norming vector for $T^*f$, hence for $T$.

Fix one step in \eqref{steps}. The inclusions \eqref{inclusions} allow a successive choice of two points
\[
             w_i\in B_D\cup R,\qquad h_i\in B_{D^*}\cup S
\]
such that
\begin{equation}\label{choose}
 \Rea g_i(Tw_i)\ge e^{-\eps}\Rea g_i(Tz_i)-1/i,\qquad
 \Rea h_i(Tw_i)\ge e^{-\eps}N(Tw_i)-1/i .
\end{equation}
Indeed $e^{-\eps}z_i\in B_G$, so taking the supremum of $\Rea g_i(T\,\cdot)$ over the first set suffices.
Next use $e^{-\eps}B_{N^*}\subset B_{G^*}$ at $Tw_i$.
All sets of generators are invariant under phases.
In these choices we do not need the old generators to belong to the new balls.

Pass to a subsequence with $w_i\wk w$, $h_i\wk g$ and with all scalar limits used below.
The bounds on the generators give $N(w_i),N^*(h_i)\le1+O(s)$.
By \eqref{choose},
\begin{align}
 \lim_i\Rea h_i(Tw_i)&\ge e^{-2\eps},\label{near}\\
 \liminf_i N(w_i-w)&\ge e^{-\eps}-N^*(f)(1+O(s)).\notag
\end{align}
For the second inequality subtract $\Rea g_i(Tw)$ in the first test.
The right side stays positive for small steps.
Lemma~\ref{generic}(2), after division by the common upper bound $1+O(s)$, gives $N(w)\le1-\sigma$ for a fixed $\sigma>0$.
Thus for some fixed $\delta>0$,
\begin{equation}\label{deficit}
             \lim_i\Rea h_i(Tw_i)-\Rea g(Tw)\ge\delta .
\end{equation}
Since $g(Tw_i)\to g(Tw)$ and $N(Tw_i)\le1+O(s)$, this gives a uniform positive lower bound for $\liminf_i N^*(h_i-g)$.
The dual assertion of Lemma~\ref{generic} gives $N^*(g)\le1-\sigma'$ with $\sigma'>0$.
Finally Lemma~\ref{contact} gives $|h_i(w_i)|\le1-\delta'$ on a tail, with $\delta'>0$ independent of the step.

We explain the order of choice of $\eta$.
The preceding constants can be chosen using just $N,T,f$ and fixed norm equivalences.
Indeed one may first impose a fixed upper bound $1+\gamma$ on the norms of the generators with $\gamma>0$ small enough that $(1+\gamma)N^*(f)<1$.
After obtaining the first separation one may decrease $\gamma$ to absorb the rescaling in Lemma~\ref{generic}, and repeat this for the dual and for Lemma~\ref{contact}.
For every fixed $\eta$ the bounds so chosen hold eventually by \eqref{steps}.
Choose a rational $\eta$ smaller than one fourth of $\sigma,\sigma',\delta'$ and $1/8$, and retain the steps for this $\eta$.
In particular $D(w),D^*(g)\le1-2\eta$ and $|h_i(w_i)|\le1-2\eta$ on a tail.

\subsection{Returning to the original samples}
Pass to a subsequence within each step and fix a representation of each generator so that on each side the points are either all old or all new.
An old point belongs to the corresponding $D$-ball and has weight one. A new point is represented by a retained weighted point times a phase.
Let the weights be $\lambda_i,\mu_i$ with limits $\lambda,\mu$.
Remove the weights and undo the corrections, retaining the phases.
For an old point keep the point itself.
This gives $Z_i\in B_D$ and $F_i\in B_{D^*}$ such that
\[
 p(w_i/\lambda_i-Z_i)+p_\star(h_i/\mu_i-F_i)\le C t .
\]
Extract $Z_i\wk x_0$, $F_i\wk f_0$ and $b(Z_i,F_i)\wk c_0$.
Here $(x_0,f_0,c_0)$ denotes the limit of the selected pairs, independently of any cell center.
By the margins just obtained, weak lower semicontinuity of the errors and $\lambda_i,\mu_i\ge1$, the triple belongs to $\PP$.
In particular $|F_i(Z_i)|\le1-\eta$ after discarding finitely many indices.
With $d_0=c_0-b(x_0,f_0)$, equations~\eqref{eval}, \eqref{near} and \eqref{deficit} give
\begin{align}
 \Rea\big(f_0(Tx_0)+d_0(u)\big)&\ge e^{-2\eps}/(\lambda\mu)-O(t),\label{oldpair}\\
 \Rea d_0(u)&\ge \delta/(\lambda\mu)-O(t)>\delta/2 .\label{positive}
\end{align}
For the latter estimate the errors in the two weak limits are at most $Ct$ after dividing by the limiting weights. A new side cannot have bounded cell index on a subsequence.
The old samples in finitely many cells form a finite set up to phases, so one of $Z_i,F_i$ would have a norm-convergent subsequence, giving $d_0=0$.

Apply \eqref{ineq} and \eqref{oldpair} to obtain
\begin{equation}\label{comparison}
            L(x_0,c_0)L_*(f_0)\le\lambda\mu+O(t+\eps).
\end{equation}
If the vector is old, then $L(x_0,c_0)-\lambda\ge s$.
Otherwise write $x_i$ for the vector component of its fine center multiplied by the phase of $w_i$.
Its distance from the corresponding phased original center is at most $h$.
The sampled differences are weakly null as the cell indices go to infinity by the tests of Section~\ref{samples}.
Hence after extraction $x_i\wk x'$ with $p(x'-x_0)\le h$.
By \eqref{uk} and boundedness of the quotient coordinates,
\begin{equation}\label{rough}
 L(x_0,c_0)-\lambda\ge c' s\lim_i p(x_i-x_0)^4-O(sh+s^2)
\end{equation}
for a constant $c'>0$ uniform over small steps.
The error $O(sh)$ comes from replacing $x'$ by $x_0$ on bounded balls.
The quadratic term of the weight contributes at most $O(s^2)$ here.
The dual difference $L_*(f_0)-\mu$ is at least $s$ for an old functional and satisfies the analogous estimate for the phased fine centers $f_i$ otherwise.

Expand the difference of products in \eqref{comparison} as
\[
       (L(x_0,c_0)-\lambda)L_*(f_0)+\lambda(L_*(f_0)-\mu).
\]
Because $t+\eps+sh+s^2=o(s)$, both sides must be new at all sufficiently small steps. Moreover
\begin{equation}\label{roughdist}
 \lim_i\big(p(x_i-x_0)+p_\star(f_i-f_0)\big)
              \le C\big((t+\eps)/s+h+s\big)^{1/4}=o_{s\downarrow0}(1).
\end{equation}

\subsection{Matching the indices}
We adapt the comparison in \cite[\S\S2.4.2--2.4.3]{Xiang}.
All limits in $i$ are taken within a fixed step. The constants below are uniform over small steps, but the tails of the sequences may depend on the step.
Let $\alpha_i,\beta_i$ be the phases of $w_i,h_i$, and let $U_i,V_i$ be the respective sampled differences before applying phases.
By \eqref{eval} and the weak limits of the original samples,
\[
 [Z_i-x_0,F_i-f_0](T)\longrightarrow d_0(u),\qquad u=\pi T.
\]
By \eqref{roughdist} and the cell radius, the limit superior of
$p(Z_i-x_0-\alpha_iU_i)+p_\star(F_i-f_0-\beta_iV_i)$ is at most $C(s^{1/4}+h)$. Hence
\[
 \limsup_i|d_0(u)-\alpha_i\beta_i[U_i,V_i](T)|\le C_T(s^{1/4}+h).
\]
If the cells differ along a subsequence, the cross tests in \eqref{tests} at the larger cell index give $[U_i,V_i](T)\to0$ there.
The same holds for distinct samples in one cell.
Boundedness and density suffice since $T$ is fixed.
For small steps the right side is less than $\delta/6$, so \eqref{positive} rules out either subsequence. On the remaining tail the cell and sample agree.
Denote by $d_i^\circ$ the defect of the original center of this cell before applying phases. The diagonal test in \eqref{tests} now gives
\begin{equation}\label{sign}
 \liminf_i\Rea(\alpha_i\beta_i d_i^\circ(u))>\delta/3 .
\end{equation}

Suppose that the two correction indices differ along a subsequence.
Suppress the subscript $i$ on the unweighted data.
Write $z=x^a+\ell U$, $g=f^a+\ell V$ for the base pair belonging to the fine center selected on the vector side and $z'=x^b+\ell U$, $g'=f^b+\ell V$ for the base pair on the functional side. Since the cell and sample agree,
\[
                    p(z-z')+p_\star(g-g')\le2h.
\]
Let $(e,\psi)$ and $(e',\psi')$ be the corresponding corrections.
Set
\[
 W=z+t e,\qquad F=g+t\psi,\qquad F'=g'+t\psi'.
\]
For $w_i=\alpha_i\lambda_i W$ replace $h_i=\beta_i\mu_i F'$ by the partner $\widehat h_i=\beta_i\widehat\mu_i F$ of $w_i$, keeping the phase $\beta_i$.
Both $w_i$ and $\widehat h_i$ belong to their respective $G$-balls by \eqref{inclusions}.

Let $q$ be the parameter $q_j$ for the first center and put $\xi=q/t^2$.
To separate the norm estimates from the estimates on finitely many tests, write
\begin{align*}
 [W,F-F']-\pi^*q
 &= [W,g-g']-t[z-z',\psi']\\
 &\quad +t\big([z,\psi]-[z',\psi']\big)\\
 &\quad +t^2\big([e,\psi]-\pi^*\xi-[e,\psi']\big).
\end{align*}
The first line on the right has norm at most $Ch$.
For the common cell index $m_i$, the sum of the other two lines has $\Gamma_{m_i}$ at most $(2t+2t^2)/m_i$ by \eqref{freeerrors}. It is uniformly bounded in norm.
Since $m_i\to\infty$, its evaluation at $T$ tends to zero.
In particular this argument includes the compact part of $T$.
Indeed, the correction functionals are weakly null, while $Kw_i\to Kw$ in norm.
Recalling $q=t^2d_i^\circ+O(h)$ gives
\[
                [W,F-F'](T)=t^2d_i^\circ(u)+O_T(h)+o_i(1).
\]
Here $o_i(1)$ tends to zero for fixed $s$. No rate in $s$ is required for this term.

The functional weights differ by $O(sh)$ by \eqref{weights}. Restoring the phases and weights, we obtain
\begin{align*}
 (\widehat h_i-h_i)(Tw_i)
 &=\alpha_i\beta_i\lambda_i\big(\widehat\mu_i[W,F-F'](T)
                    +(\widehat\mu_i-\mu_i)[W,F'](T)\big)\\
 &=\alpha_i\beta_i\lambda_i\widehat\mu_i t^2d_i^\circ(u)+O_T(h)+o_i(1).
\end{align*}
Since the weights are at least one, \eqref{sign} gives the lower bound below. For the upper bound use \eqref{near} and the admissibility of the partner.
\[
 \delta t^2/4-C_T h\le\liminf_i\Rea\big((\widehat h_i-h_i)(Tw_i)\big)
 \le\norm T_G-e^{-2\eps}\le e^{2\eps}-e^{-2\eps}.
\]
This contradicts $h+\eps=o(t^2)$ for small steps.
The correction indices therefore agree on a tail.
By disjointness of the assigned index sets, the fine center, sample and correction all agree.

\subsection{The Hilbert space estimate}
We now evaluate the original corrected pairs, using only the equality of their indices from the preceding comparison.
Let $(x_i,f_i,c_i)$ be the common fine center with phases included, so its third coordinate carries the phase $\alpha_i\beta_i$. Extract a weak limit $(x,f_1,c)\in\PP$.
By \eqref{individual}, bilinearity and boundedness of the weights,
\[
                   b(w_i,h_i)-\lambda_i\mu_i c_i\wk0.
\]
The sampled differences and the corrections are weakly null, so
\[
 w_i\wk\lambda x,\qquad h_i\wk\mu f_1,\qquad b(w_i,h_i)\wk\lambda\mu c.
\]
Set $A=\Rea(f_1(Kx)+c(u))=\Rea(f_1(Tx)+(c-b(x,f_1))(u))$.
Since $Kw_i\to\lambda Kx$ in norm, \eqref{near} gives the exact comparison
\[
 \lambda\mu A=\lim_i\Rea h_i(Tw_i)\ge e^{-2\eps},\qquad
 A\ge e^{-2\eps}/(1+2s)^2 .
\]
Apply \eqref{ineq} to the limit triple. Since $1/A\le\lambda\mu e^{2\eps}$, $\norm T_G\le e^{2\eps}$ and $\norm T_p\le e^{2d(N,p)}$, division by $A$ gives
\begin{equation}\label{finecomp}
 L(x,c)L_*(f_1)\le\lambda\mu e^{2\eps}
       (e^{2\eps}+C\eps\norm T_p)=\lambda\mu+O(\eps).
\end{equation}

Pass to a subsequence on which all norms and distances below converge.
Write $a,b_*,r$ for the limits of $p(x_i-x),p_\star(f_i-f_1),|c_i-c|$.
The Hilbert identity gives $\lim_i|c_i|^2=|c|^2+r^2$. By \eqref{uk}, \eqref{weights} and phase invariance,
\[
 L(x,c)-\lambda\ge s\kappa M^{-4}a^4+s^2M^{-2}r^2,\qquad
 L_*(f_1)-\mu\ge s\kappa M^{-4}b_*^4 .
\]
Both differences are nonnegative. Expanding the product in \eqref{finecomp} and using the uniform upper bound on $M$ yields $s(a^4+b_*^4)+s^2 r^2\le C\eps$. Therefore
\begin{equation}\label{close}
 \lim_i\rho((x_i,f_i,c_i),(x,f_1,c))=a+b_*+r
 \le C\big((\eps/s)^{1/4}+\sqrt\eps/s\big).
\end{equation}
Extract $\alpha_i\to\alpha$, $\beta_i\to\beta$.
The unphased fine centers have the same limiting distance to the fixed point
$(\bar\alpha x,\bar\beta f_1,\overline{\alpha\beta}\,c)\in\PP$, since the phase action is isometric for $\rho$ and the centers are bounded.
Their cell indices tend to infinity. By \eqref{away} this limit is at least $h/2$, whereas \eqref{scales} gives $C(s^{49/4}+s^{24})=o(h)$.
This contradiction proves Theorem~\ref{criterion}.\hfill$\square$

\begin{proof}[Proof of Corollary~\ref{finitedim}]
Every finite-dimensional quotient admits a bounded linear section, obtained by lifting a basis, and is Hilbertian.
By Lemma~\ref{uniform}, $\mathcal W(X)$ is a dense linear subspace of the finite-dimensional space $\K(X)^\perp$ and therefore equals it. Thus \eqref{tensorcondition} holds.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Parts~(1) and~(2) were proved in Section~\ref{traces}.
The quotient is Hilbertian and the section $B$ is bounded.
Lemma~\ref{Q} supplies the auxiliary norms and Corollary~\ref{tensorlimits} gives \eqref{tensorcondition}. Theorem~\ref{criterion} now proves part~(3).
\end{proof}

\section{Classification and direct sum decompositions}\label{consequences}
For each $\theta$ and either field let $X$ be a space from Theorem~\ref{main} with one of the norms in part~(3). We use the idempotents of $\A_\theta$ to classify the quotient algebras and to study decompositions of $X$.

\subsection{When do two weights give isomorphic algebras?}
For each weight sequence $\theta$ put $J_\theta=\{j:\theta_j>0\}$ and $Z_\theta=\{j:\theta_j=0\}$.

\begin{proposition}\label{classify}
The algebras $\A_\theta$ and $\A_\vartheta$ over the same field are isomorphic as Banach algebras if and only if $Z_\theta$ and $Z_\vartheta$ have the same cardinality and there are a bijection $\sigma:J_\theta\to J_\vartheta$ and a constant $C\ge1$ such that
\[
 C^{-1}\theta_j\le\vartheta_{\sigma(j)}\le C\theta_j\qquad(j\in J_\theta).
\]
\end{proposition}
\begin{proof}
By \eqref{product}, the elements with square zero form the subspace $\{0\}\oplus\ell_2(Z_\theta)$.
An isomorphism maps this subspace onto its counterpart for $\vartheta$.
Comparing their Hilbert space dimensions gives the condition on the zero sets.

Call a nonzero idempotent primitive if it cannot be written as the sum of two nonzero idempotents whose product is zero.
The idempotents with scalar coordinate zero are precisely the finite sums of distinct elements
\[
 p_j^\theta=(0,\mathbf e_j/\theta_j),\qquad j\in J_\theta .
\]
Indeed, each nonzero coordinate must be $1/\theta_j\ge1$, so only finitely many can occur.
The idempotents with scalar coordinate one are the complements of these sums.
Each $p_j^\theta$ is primitive. A complement is primitive precisely when the sum includes all positive coordinates, since any omitted $p_j^\theta$ can be split off.
In the case of the full sum, a splitting would require a nonzero scalar-zero summand supported outside $J_\theta$, which is impossible.

If $J_\theta$ is finite, there are $|J_\theta|+1$ primitive idempotents.
Their number determines $|J_\theta|$, and any bijection of the finite positive sets satisfies the required bounds for some $C$.
If $J_\theta$ is infinite, the primitive idempotents are exactly the $p_j^\theta$.
An isomorphism permutes them between the two algebras.
Boundedness of the isomorphism and its inverse gives the comparison since $\norm{p_j^\theta}_{\A}=1/\theta_j$.

Conversely, extend $\sigma$ to a permutation of $\N$ by matching the zero sets.
Keep the scalar coordinate fixed and send $a$ to $b$, where
\[
 b_{\sigma(j)}=
 \begin{cases}
 (\theta_j/\vartheta_{\sigma(j)})a_j,&j\in J_\theta,\\
 a_j,&j\in Z_\theta .
 \end{cases}
\]
The bounds give a bounded linear bijection with bounded inverse, and \eqref{product} gives multiplicativity.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{continuum}]
For $s>0$ choose $\theta_j^{(s)}=2^{-\lfloor sj\rfloor}$. These weights are positive and tend to zero.
For integers $m\ge0$ the number of primitive idempotents of norm at most $2^m$ in $\A_{\theta^{(s)}}$ is
\[
 n_s(m)=\#\{j\ge1:sj<m+1\}=\frac{m}{s}+O_s(1).
\]
An isomorphism between the algebras for $s$ and $t$ permutes the primitive idempotents by the proof of Proposition~\ref{classify}. Choosing an integer $k\ge0$ so that $2^k$ bounds the norms of both the isomorphism and its inverse, we obtain $n_s(m)\le n_t(m+k)$ and $n_t(m)\le n_s(m+k)$ for every $m$.
Dividing by $m$ and passing to the limit gives $s=t$.
Choose for each $s$ a space with one of the norms in Theorem~\ref{main}(3).
An isomorphism of two such spaces would induce an isomorphism of their Calkin algebras by conjugation, since conjugation preserves compactness.
\end{proof}

\subsection{Projections and direct sums}
For a projection $P$ write $[P]$ for its class modulo compact operators.
A projection has infinite rank exactly when its class is nonzero.
Since $\Cal(X)$ is commutative, any two mutually annihilating projections $P,Q$ on $X$ satisfy
\[
                    [Q]\Cal(X)[P]=\{0\}.
\]
Consequently every bounded operator $T:PX\to QX$ is compact.
Indeed, extending $T$ to $X$ by $TP$ and including its values in $X$ gives an operator whose class belongs to this corner.
Restricting it to $PX$ gives the assertion.

\begin{proof}[Proof of Corollary~\ref{summands}]
Choose $\theta$ with exactly $m-1$ positive entries.
The idempotents $p_j^\theta$ for $j\in J_\theta$, together with
\[
                     p_*=\one-\sum_{j\in J_\theta}p_j^\theta ,
\]
are nonzero, mutually annihilating and sum to $\one$.
Applying the unital multiplicative section $B$ gives $m$ mutually annihilating projections with sum $I$.
Their classes are nonzero, so the ranges are infinite dimensional. They are pairwise nonisomorphic since every bounded operator between distinct ranges is compact.

Conversely, in any finite topological direct sum decomposition, the coordinate projections onto infinite-dimensional summands give mutually annihilating nonzero idempotents in $\A_\theta$.
At most one of these has scalar coordinate one.
Each of the others is a sum of the $p_j^\theta$ over a nonempty subset of $J_\theta$, and these subsets are pairwise disjoint.
There are at most $1+|J_\theta|=m$ such summands in total.
\end{proof}

In a decomposition into $m$ infinite-dimensional summands as above, none of them can split further into two infinite-dimensional summands.
When $J_\theta$ is infinite, the same construction using any finite subset of $J_\theta$ and the complementary idempotent gives decompositions of every finite length.

\begin{corollary}\label{projs}
For constant weight zero, every projection on $X$ has finite rank or finite-dimensional kernel.
For constant weight one, $X$ admits a sequence $(P_j)$ of mutually annihilating infinite-rank projections such that, for every nonempty finite $F\subset\N$,
\[
 \left\|\sum_{j\in F}P_j\right\|\asymp
 \left\|\sum_{j\in F}[P_j]\right\|_{\Cal(X)}\asymp |F|^{1/2}.
\]
Every bounded operator on $P_jX$ is a scalar multiple of the identity plus a compact operator, and every bounded operator from $P_jX$ to $P_kX$ is compact for $j\ne k$.
Both examples admit the norms of Theorem~\ref{main}(3).
\end{corollary}
\begin{proof}
For constant weight zero the only idempotents are $0$ and $\one$, so either $P$ or $I-P$ is compact.
For constant weight one put $P_j=R_{\mathbf e_j}$.
The corresponding sum of idempotents in $\A_\theta$ has norm $|F|^{1/2}$.
The quotient isomorphism and the bounded section give the estimates, with constants independent of $F$.
The corner $[P_j]\Cal(X)[P_j]$ is $\F[P_j]$.
Extending operators as above and restricting back to $P_jX$ proves the scalar-plus-compact property.
Compactness between different ranges follows from the vanishing of the corresponding corners.
\end{proof}

\subsection{Finite powers and complemented subspaces}
The renorming criterion gives the same conclusion on a larger class of spaces.
We allow a new choice of norm on each space.

\begin{proposition}\label{stability}
If $X$ satisfies the hypotheses of Theorem~\ref{criterion}, then so does every nonzero complemented subspace of $X^n$ for each integer $n\ge1$.
\end{proposition}
\begin{proof}
Consider first $Y=X^n$.
The space $\LL(Y)$ consists of $n$-by-$n$ matrices over $\LL(X)$, with compactness equivalent to compactness of every entry. Thus $\LL(Y)$ is reflexive,
\[
                   \Cal(Y)\simeq M_n(\Cal(X))
\]
as Banach algebras, and the quotient map admits a bounded linear section acting entrywise.
Here the matrix algebra may be given any Banach algebra norm equivalent to the finite product norm.
An equivalent Hilbert norm is given by $|U|^2=\sum_{r,s}|U_{rs}|^2$, using an equivalent Hilbert norm on $\Cal(X)$ for the entries.
For the two auxiliary norms take the fourth-power sums of $p$ and $p_\star$, respectively.
To verify \eqref{fourth}, pass to a subsequence realizing the lower limit on the left and then extract limits of the individual component norms and distances.
Summing the component inequalities gives the result.

Let $J_s:X\to Y$ and $P_r:Y\to X$ be the coordinate injections and projections.
Given $\Phi\in\K(Y)^\perp$, define $\Phi_{rs}(A)=\Phi(J_r A P_s)$ for $A\in\LL(X)$.
Each $\Phi_{rs}$ annihilates $\K(X)$. By Lemma~\ref{uniform} and \eqref{tensorcondition}, write $\Phi_{rs}$ as a weak limit of $[x_i,f_i]$ with both factors weakly null, the sequences depending on $r,s$.
For $T\in\LL(Y)$,
\[
 [J_s x_i,P_r^*f_i](T)=f_i(P_r T J_s x_i)\longrightarrow\Phi_{rs}(P_r T J_s).
\]
Since $\LL(Y)$ is reflexive, this gives weak convergence in $\LL(Y)^*$.
The factors are weakly null, so the limiting functional belongs to $\mathcal W(Y)$.
By linearity of $\mathcal W(Y)$ in Lemma~\ref{uniform}, the sum of these functionals also belongs to $\mathcal W(Y)$. The sum is $\Phi$, proving \eqref{tensorcondition} for $Y$.

Now let $Z$ be a nonzero complemented subspace of $Y$, with inclusion $J$ and bounded projection $P:Y\to Z$ such that $PJ=I_Z$. The maps
\[
 R(S)=JSP\quad(S\in\LL(Z)),\qquad C(T)=PTJ\quad(T\in\LL(Y))
\]
preserve compactness and satisfy $CR=\Id_{\LL(Z)}$. Thus $\LL(Z)$ is reflexive, and the induced maps on the quotients satisfy $\overline C\,\overline R=\Id_{\Cal(Z)}$.
It follows that $\Cal(Z)$ is Hilbertian and $C B_Y\overline R$ is a bounded linear section if $B_Y$ is one for $Y$.
Pull back the two auxiliary norms by $J$ and $P^*$. Both maps are bounded below since $PJ=I_Z$, and both preserve weak convergence, so \eqref{fourth} follows.
Finally, for $\Phi\in\K(Z)^\perp$ we have $\Phi\circ C\in\K(Y)^\perp$.
If $[y_i,g_i]\wk\Phi\circ C$, applying $R^*$ gives $[Py_i,J^*g_i]\wk\Phi$. This proves \eqref{tensorcondition} for $Z$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{finitepowers}]
Apply Proposition~\ref{stability} and Theorem~\ref{criterion} to the spaces of Theorem~\ref{main}.
For $n\ge2$ the matrix units give noncommuting elements of $M_n(\A_\theta)$.
As $\A_\theta$ is commutative and unital, the center of this matrix algebra is $\A_\theta I_n$.
Any Banach algebra isomorphism restricts to an isomorphism of the centers.
The weights in the proof of Corollary~\ref{continuum} therefore give continuum many isomorphism classes for each fixed $n$.
\end{proof}

\section{The quotient norm and the norm of the section}\label{norms}

The term \emph{Hilbertian} refers to the Banach space isomorphism class of the quotient.
For the infinite-dimensional Calkin algebras of Theorem~\ref{main}, the quotient norm can never be a Hilbert norm.
The class of the identity is a nonzero idempotent of norm at most one and hence has norm one.
By Ingelstam's theorems \cite[Theorems~1 and~2]{Ing}, a real or complex Hilbert space with a submultiplicative Hilbert norm and an identity of norm one is finite dimensional.

For the algebras here there is a short direct argument.
Suppose such a Hilbert norm exists.
Choose a unit vector $v$ in the ideal $H$ orthogonal to $\one$.
For real $t$,
\[
 \norm{\one+2tv+t^2v^2}^2\le\norm{\one+tv}^4=(1+t^2)^2 .
\]
Comparison of the quadratic terms gives $4+2\Rea\ip{v^2}{\one}\le2$.
Since $\norm{v^2}\le1$, we get $\norm{v^2+\one}^2\le0$, impossible because $v^2$ belongs to the proper ideal $H$.

We now return to the algebra norm $\norm{(\lambda,a)}_{\A}=|\lambda|+\norm a_2$.
For an equivalent norm $D$ on $X$ put $\norm{T}_{\mathrm{ess},D}=\inf_{K\in\K(X)}\norm{T+K}_D$.

\begin{proposition}\label{isometric}
For each $\theta$ and either field, the space in Theorem~\ref{main} admits an equivalent norm $D_0$ such that
\begin{equation}\label{exactsection}
       \norm{B_u}_{\mathrm{ess},D_0}=\norm{B_u}_{D_0}=\norm u_{\A}
       \qquad(u\in\A_\theta).
\end{equation}
For every $\delta>0$ there is a norm $N$ as in Theorem~\ref{main}(3) satisfying \eqref{introalmost}.
For any strictly convex norm $N$ with universal norm attainment, there is no unital isometric algebra homomorphism from $\A_\theta$ into $(\LL(X),\norm{\cdot}_N)$.
\end{proposition}
\begin{proof}
Let $P$ be the original norm on $X$ from Section~\ref{traces}.
Write $Q_n:X\to\A_{\theta,n}$ for the free block projection, regarded as a map into the finite-dimensional algebra with its original sum norm.
In the real case $\norm{Q_nz}_{\A_{\theta,n}}\le P(z)$.
In the complex case the real and imaginary parts give the same bound with $2P(z)$ on the right.
With $u_n=(\lambda,p_n a)$ for $u=(\lambda,a)$, we have
\[
 Q_nB_u z=u_nQ_n z,\qquad Q_n e_n=\one_n,\qquad Q_m e_n=0\quad(m\ne n),
\]
where $\one_n$ is the unit of $\A_{\theta,n}$. Define
\begin{equation}\label{adapted}
 \begin{aligned}
 P_{\mathrm{op}}(z)&=\sup_{\norm v_{\A}\le1}P(B_vz),\\
 D_0(z)&=\max\left\{C^{-1}P_{\mathrm{op}}(z),\,\sup_{n\ge n_0}\norm{Q_nz}_{\A_{\theta,n}}\right\},
 \end{aligned}
\end{equation}
where $C\ge1$ bounds $P_{\mathrm{op}}(e_n)$ uniformly.
Such a constant exists since $(e_n)$ is bounded and $B$ is bounded.
The identity $B_{\one}=I$ gives $P\le P_{\mathrm{op}}$.
Hence both norms are equivalent to $P$.
Multiplicativity gives $P_{\mathrm{op}}(B_u z)\le\norm u_{\A}P_{\mathrm{op}}(z)$, and contractive truncation gives the corresponding bound for the supremum over $n$.
Thus $D_0(B_u z)\le\norm u_{\A}D_0(z)$.

Now $D_0(e_n)=1$. For compact $K$, weak nullity of $(e_n)$ implies $D_0(Ke_n)\to0$. Testing on $e_n$ gives
\[
 \norm{B_u+K}_{D_0}\ge\limsup_n D_0((B_u+K)e_n)
       \ge\lim_n\norm{u_n}_{\A_{\theta,n}}=\norm u_{\A}.
\]
This proves \eqref{exactsection}.
Take $N$ from the dense set in Theorem~\ref{main}(3) with $2d(N,D_0)<\log(1+\delta)$.
Operator norms change by factors between $e^{-2d(N,D_0)}$ and $e^{2d(N,D_0)}$.
Taking the infimum over compact perturbations gives the same bounds for the quotient norms and proves \eqref{introalmost}.

Finally, suppose such an isometric homomorphism exists, and let $S$ be the image of $(0,\mathbf e_1)$.
Then $\norm S_N=1$, $\norm{I-S}_N=2$ and $S^2=\theta_1 S$.
At a unit vector $x$ where $I-S$ attains its norm, equality in the triangle inequality and strict convexity imply $Sx=-x$.
It follows that $x=S^2x=-\theta_1x$, which is impossible.
\end{proof}

The auxiliary norm in \eqref{adapted} also provides an explicit example of the dependence of norm attainment on the choice of norm.

\begin{proposition}\label{nonattain}
Let $a$ be a real unit vector of $\ell_2$ with infinite support.
Over either field, $R_a$ has norm one for $D_0$ and fails to attain it.
\end{proposition}
\begin{proof}
First consider the real space and fix $z\ne0$.
We have $\Psi(R_a z)\le\Psi(z)$ and, in each ordinary coordinate at level $n$, the original block norm decreases by a factor at most $\norm{p_n a}_2<1$.
At least one such coordinate is nonzero.
Taking the $\ell_2$ norm of the profile gives $P(R_a z)<P(z)$.
For complex $z$ with $R_a z\ne0$, choose a phase $\alpha$ for which $P(R_a z)=P(\Rea(\alpha R_a z))$.
Since $a$ is real, the latter equals $P(R_a\Rea(\alpha z))<P(\Rea(\alpha z))\le P(z)$.
For $z\ne0$ with $R_a z=0$ the inequality is immediate.

For each $z\in X$, the map $v\mapsto B_vz$ from $\A_\theta$ to $X$ is compact.
Indeed $X$ has a dense span of finitely supported generators by its definition in Section~\ref{traces}.
For a finite linear combination of them the map has finite rank by truncation.
Approximating $z$ in norm approximates the map in operator norm since $B$ is bounded.
As $\A_\theta$ is reflexive, the supremum defining $P_{\mathrm{op}}(R_a z)$ is attained at some $v$ in its unit ball.
If $z\ne0$ and $B_vz\ne0$, commutativity gives
\[
 P_{\mathrm{op}}(R_a z)=P(R_aB_v z)<P(B_v z)\le P_{\mathrm{op}}(z).
\]
If $B_vz=0$, then $P_{\mathrm{op}}(R_a z)=0<P_{\mathrm{op}}(z)$ as well.

Also $\norm{Q_n R_a z}_{\A_{\theta,n}}\le\norm{p_na}_2\norm{Q_nz}_{\A_{\theta,n}}<D_0(z)$ for $z\ne0$.
Convergence of the block expansion gives $\norm{Q_nz}_{\A_{\theta,n}}\to0$.
Thus the left side tends to zero, so its supremum is still strictly smaller than $D_0(z)$.
Consequently $D_0(R_a z)<D_0(z)$ for every nonzero $z$.
Equation~\eqref{exactsection} gives the asserted norm.
\end{proof}

\clearpage
\section*{Statements and declarations}
\begingroup\small
\noindent\textbf{Funding.}
Daniel Kmita was financed in part by the Coordena\c c\~ao de Aperfei\c coamento de Pessoal de N\'ivel Superior -- Brasil (CAPES) -- Finance Code 001.
Carlos Lizama acknowledges support from the Agencia Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT) grant 1260057.

\smallskip
\noindent\textbf{Competing interests.}
The authors declare that they have no competing interests.

\smallskip
\noindent\textbf{Data availability.}
No datasets were generated or analysed in this study.

\endgroup
\section*{Declaration of generative AI use}
\begingroup\small\noindent
The authors used ChatGPT (OpenAI) to develop the mathematical construction, derive and check arguments, and draft and revise the manuscript.
The authors take responsibility for the mathematical statements, proofs and presentation.

\endgroup
\end{document}